\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,left=1.09in,right=1.09in,top=1.02in,bottom=1.08in,headheight=22pt,headsep=20pt,footskip=33pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,courier,microtype,fancyhdr,xcolor,enumitem,titlesec,booktabs,needspace}
\usepackage[scaled=.91]{helvet}
\microtypesetup{expansion=false}
\definecolor{navy}{HTML}{17232C}
\definecolor{jade}{HTML}{20485A}
\definecolor{grayink}{HTML}{465D6D}
\usepackage[colorlinks=true,linkcolor=jade,urlcolor=jade,citecolor=jade,hyperfootnotes=false,bookmarksnumbered,bookmarksopen,bookmarksopenlevel=0]{hyperref}
\hypersetup{pdftitle={Algebraically independent dynamical degrees at every index},pdfsubject={Arithmetic degrees on one map and undecidability of equality},pdfauthor={Thomas Coverdale}}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{jade}\leaders\hrule height\headrulewidth\hfill}}
\fancypagestyle{front}{\fancyhead[L]{}\fancyhead[R]{}\renewcommand{\headrulewidth}{0pt}}
\titleformat{\section}{\large\color{navy}\bfseries}{\thesection.}{.45em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{jade}}{\thesubsection.}{.4em}{}
\titlespacing*{\section}{0pt}{14pt plus 4pt minus 3pt}{5pt}
\titlespacing*{\subsection}{0pt}{10pt plus 3pt minus 3pt}{3pt}
\setlist{leftmargin=1.65em,topsep=3pt,itemsep=1pt,parsep=1pt}

\newtheoremstyle{main}{7pt}{6pt}{\itshape}{}{\bfseries\color{navy}}{.}{.5em}{}
\theoremstyle{main}
\newtheorem{primary}{Theorem}

\newtheorem*{deduction}{Corollary}
\newtheorem*{readoutlemma}{Lemma (Degree formula)}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{definition}

\newcommand{\tagline}[1]{\par\Needspace{3\baselineskip}\noindent\textbf{#1.}\enspace}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\disclosure}{%
\begingroup\renewcommand{\thefootnote}{}\footnotetext{%
\noindent\textsc{Use of AI.} Thomas Coverdale directed the project through prompts. OpenAI's ChatGPT and Codex generated the proposed results, constructions and proofs, drafted and revised the text, researched the references and developed the Lean formalization. The author has not independently verified the proofs or citations. For the scope of the Lean proofs and instructions for reproducing them, see Appendix~\ref{sec:verification}.}\endgroup}
\newenvironment{synopsis}{\begin{list}{}{\leftmargin=1.55em\rightmargin=1.55em}\item\small\textsc{Abstract.}\enspace}{\end{list}}

\newcommand{\crit}{\hyperref[crit:sep]{separation lemma~(\ref*{crit:sep})}}
\newcommand{\proofpage}[2]{\hyperref[#1]{#2} (p.~\pageref{#1})}
\newcommand{\startsection}[1]{\Needspace{12\baselineskip}\section{#1}}
\newcommand{\parttitle}[1]{\par\medskip\noindent{\large\bfseries\color{navy}#1}\par\nobreak\smallskip}
\begin{document}
\pdfbookmark[1]{Main results}{main}
\thispagestyle{front}
\begin{center}
{\fontsize{19.5}{23.8}\selectfont\bfseries\color{navy}Algebraically independent dynamical degrees\\at every index\par}
\vspace{5pt}
{\large\itshape\color{jade}Arithmetic degrees on one map and undecidability of equality\par}
\vspace{10pt}
{\large Thomas Coverdale\par}\vspace{2pt}
{\small\href{mailto:thomasrcoverdale@gmail.com}{\texttt{thomasrcoverdale@gmail.com}}\par}
\end{center}
\begin{synopsis}
For every $k\ge1$ we construct birational maps of $\mathbb P^{5k}$ whose $k$th dynamical degrees form an infinite algebraically independent sequence over $\overline{\Q}$. The same sequence works over every ground field, answering a question of Nguyen. For $k\ge4$ we also realize independence in the optimal dimension $k+1$.

One birational map of $\mathbb P^8$ over $\Q$ realizes infinitely many algebraically independent arithmetic degrees at rational points. For another fixed birational map, equality and algebraicity of arithmetic degrees are undecidable as the rational points vary. In fixed dimension we construct pairs of birational maps whose first dynamical degrees are always transcendental. It is undecidable whether the two degrees are equal or algebraically independent.

We also obtain a counterexample to the weak Perron conjecture for polynomial maps at higher indices. Theorems A--D are formalized in Lean~4 using graph sections for higher degrees. Appendix~C distinguishes the formal results from further deductions.
\end{synopsis}

\pdfbookmark[2]{Theorem A. Dynamical degrees at every index}{mainA}
\parttitle{The field generated at a fixed index}
\noindent For a dominant rational self-map $f$ of projective space, the first dynamical degree $\lambda_1(f)$ is the exponential growth rate of $\deg f^n$. More generally, $\lambda_k(f)$ measures the growth of the degree of the inverse image of a general linear section of codimension $k$, computed on the graph.

Bell, Diller and Jonsson~\cite{BDJ} obtained a transcendental first dynamical degree on $\mathbb P^2$, and Bell, Diller, Jonsson and Krieger~\cite{BDJK} did so for birational maps. Both constructions exclude characteristic two. Nguyen~\cite[p.~4, before Corollary~C]{N} asked whether, for fixed $k$, the $k$th dynamical degrees on normal projective varieties generate a field of infinite transcendence degree over $\overline{\Q}$. He noted that even transcendence degree two was open.

\begin{primary}[Dynamical degrees at every index]\label{thm:all}
There are explicit birational maps $f_j$ of $\mathbb P^5$, $j\ge1$, with first dynamical degrees $a_j$ independent of the ground field. For each $k\ge1$, acting by $f_j$ on each of $k$ disjoint blocks of affine coordinates gives a birational map $g_{j,k}$ of $\mathbb P^{5k}$ with
\[
       \lambda_1(g_{j,k})=a_j,\qquad \lambda_k(g_{j,k})=a_j^k .
\]
For fixed $k$ the sequence $(a_j^k)_{j\ge1}$ is algebraically independent over $\overline{\Q}$ and generates a field of transcendence degree $\aleph_0$ over $\Q$. In particular, all $k$th dynamical degrees in this dimension together generate a field of infinite transcendence degree over $\overline{\Q}$.
\end{primary}

\noindent We first prove the \proofpage{sec:powers}{power identity} and then \proofpage{sec:five}{construct the maps $f_j$}.
\disclosure
\clearpage
\markboth{Main results}{}
\pdfbookmark[2]{Theorem B. Arithmetic degrees on a fixed map}{mainB}
\parttitle{One map, infinitely many arithmetic degrees}
\noindent For a point $P$ with defined forward orbit, write $\alpha_f(P)$ for the limit of $\max\{1,h(f^n(P))\}^{1/n}$ when it exists, where $h$ is the absolute logarithmic height. Lesieutre and Satriano~\cite[Theorem~2]{LS} found infinitely many distinct arithmetic degrees at algebraic points on a single birational map of $\mathbb P^4$, disproving the finiteness assertion in~\cite[Conjecture~6(c)]{KS}. They suggested restricting to points of bounded degree over $\Q$~\cite[Remark~5(2)]{LS}. Even rational points suffice for algebraic independence.

\begin{primary}[Arithmetic degrees on a fixed map]\label{thm:arithmetic}\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item A single explicit birational map of $\mathbb P^8$ over $\Q$ has rational points $P_q$, $q\ge2$, with strictly increasing, algebraically independent arithmetic degrees over $\Q$. The same numbers occur as first dynamical degrees in a one-parameter family of birational maps of $\mathbb P^7$ of bounded degree.
\item An explicit birational map of $\mathbb P^7$ over $\Q$ has a sequence of points over $\overline{\Q}$ whose arithmetic degrees are algebraically independent over $\Q$.
\end{enumerate}
\end{primary}
\noindent The proofs use \proofpage{sec:eight}{an integer parameter} in \textup{(i)} and \proofpage{sec:one-map}{roots of unity} in \textup{(ii)}.

\pdfbookmark[2]{Theorem C. Equality and algebraicity}{mainC}
\parttitle{Deciding equality and algebraic dependence}
\noindent Xie~\cite[Remark~1.3 and Theorem~1.4]{X} gives an algorithm to approximate dynamical degrees on the projective inputs considered here. Sufficiently accurate approximations distinguish any two unequal values. What can an algorithm decide when the two values might coincide?

\begin{primary}[Exact decisions for birational maps]\label{thm:renewal}
In a fixed dimension there is an effective family of birational self-maps of projective space over $\Q$ for which the following tests are undecidable from the equations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Given $f,g$, decide whether $\lambda_1(f)=\lambda_1(g)$. The strict comparison test $\lambda_1(f)>\lambda_1(g)$ is also undecidable.
\item Given $f$, decide whether $\lambda_1(f)$ is algebraic over $\Q$.
\end{enumerate}
Each map comes with a rational point $P$ with defined forward orbit and $\alpha_f(P)=\lambda_1(f)$. The same tests are therefore undecidable for these arithmetic degrees. For each prime $p$, the conclusions hold over $\mathbb F_p$ for dynamical degrees and over $\mathbb F_p(t)$ for arithmetic degrees with function-field height.
\end{primary}

\noindent The next result links undecidability to algebraic independence. Even when both degrees are known to be transcendental, one cannot decide whether they are equal or algebraically independent.

\pdfbookmark[2]{Theorem D. Equality or algebraic independence}{mainD}
\begin{primary}[Equality or algebraic independence]\label{thm:pair}
From a program and its input one can effectively construct two birational maps of projective space in a fixed dimension. Their first dynamical degrees $\lambda_+$ and $\lambda_-$ are always transcendental. If the program runs forever, they are equal. If it halts, they are algebraically independent over $\Q$.

The construction gives the same pair over $\Q$ and every finite prime field. It also supplies points realizing the pair as arithmetic degrees over $\Q$ and $\mathbb F_p(t)$. Thus equality and algebraic dependence are undecidable even on this family of transcendental pairs.
\end{primary}

\noindent In the \proofpage{sec:classification}{proof of Theorems~\ref*{thm:renewal} and~\ref*{thm:pair}}, the input changes a single exponent. For the arithmetic tests in Theorem~\ref{thm:renewal}, one can fix the map and vary only the rational point (Theorem~\ref{thm:fixedarithmetic}).
\clearpage
\pdfbookmark[2]{The common remainder}{method}
\parttitle{Why one error series suffices}
\noindent In our basic construction each zero of the denominator starts a sequence of poles. Its multiplicity scales every subsequent order, while the recurrence for the orders is the same at every new zero. Counting the zeros gives a series $S(z)=\sum_{n\ge0}u_nz^{n+1}$ whose positive crossing $S(z)=1$ is the reciprocal of the growth rate (Proposition~\ref{prop:renewalroot}).

On a long interval $[a,b)$ the recurrence follows a single linear rule. Continuing that rule forever gives a rational series and hence an algebraic approximation to the crossing. The key is to vary the initial orders so that the crossings move but the discarded series $R_a$ stays the same. Its coefficients are nonnegative and vanish through degree $b$. Thus, for $0<z'<z$ in the interval of convergence,
\[
       0<R_a(z')\le (z'/z)^{b+1}R_a(z).
\]
The root errors are comparable to the remainders there, so at distinct crossings they have different orders of magnitude. In a polynomial relation of least total degree the partial derivative in the first variable used, in decreasing order of the crossings, cannot vanish. That variable contributes the dominant error. The polynomial is consequently nonzero at the approximating tuple, yet its value is too small for the algebraic norm bound. This is Lemma~\ref{crit:sep}.

\tagline{Where the common error comes from}
In the five-dimensional construction, the first change after such an interval occurs at $T=-1$ at time $b$. The alternatives $11T$ and $3T-2$ in \eqref{eq:fiveupdate} are then $-11$ and $-5$. The observed order $u_{b+1}$ exceeds its continuation by six, so the remainder starts with $6z^{b+2}$. Increasing the initial parameter $C$ by one adds $60^n$ to both orders at time $n$ and leaves that remainder unchanged.

Three properties of the matrices play different roles. Nonnegative entries keep the actual orders above their linear continuation. Equal row sums preserve the common shift. In Section~\ref{sec:classification} strictly positive entries propagate a discrepancy in any coordinate to every coordinate. This last feature lets a computation control whether two transcendental degrees coincide or separate.

\tagline{Consequences}
Products and inverses give smaller dimensions for independence in Section~\ref{sec:smaller} and transfer the decision results to every index in Section~\ref{sec:alldecisions}. For polynomial maps the distinction between the first and higher indices matters. The counterexample on p.~\pageref{sec:perron} uses the penultimate degree of a birational polynomial map. The argument leaves the first degree and the case of polynomial automorphisms unresolved.

\section{From dimension five to every index}\label{sec:powers}
Nguyen's Corollary~C~\cite{N} gives infinite transcendence degree for generating functions over $\mathbb C(z)$. Passing to growth rates can lose independence. For example, the series in Nguyen's construction come from iterates of a single map, whose rates are powers of one number. We first construct independent rates and then raise each of them to the same power.

\begin{theorem}[The five-dimensional family]\label{thm:five}
There is an explicit sequence of birational self-maps of $\mathbb P^5$ whose first dynamical degrees form a strictly increasing, algebraically independent sequence over $\mathbb Q$. The formulas give the same sequence over every field. Each value is attained as an arithmetic degree at an explicit rational point over $\mathbb Q$ and at a point over $\mathbb F_p(t)$ for each prime $p$.
\end{theorem}

Theorem~\ref{thm:five} is proved in Section~\ref{sec:five}. We first show how it implies Theorem~\ref{thm:all}. The main issue is geometric. In the product formula one term has exactly the desired rate. We bound all other terms from above, then compare the product coordinates with the ordinary projective coordinates on the common affine chart.

\subsection{Graph sections in ordinary coordinates}\label{sec:graphchart}
Let $K$ be any field. Write $D_i(g)$ for the graph multidegree in dimension $m$ obtained from $i$ independent target hyperplanes and $m-i$ independent source hyperplanes. More precisely, let $x$ be the coordinate tuple in $K(x_1,\ldots,x_m)$, let $y=g(x)$, and impose these affine linear equations in $K[x,y]$ after extending scalars to the rational function field in their coefficients. We use the dimension of the quotient over that field, equivalently the sum of the local lengths after extending the coefficients to an algebraic closure. This convention includes multiplicities in positive characteristic. The finite-difference calculation in Appendix~\ref{sec:graphfiltration} gives the section formula used below. For the ordinary projective chart $D_0(g)=1$ and $D_1(g)=\deg g$. We write $\lambda_i(g)$ for the limit of $D_i(g^n)^{1/n}$ whenever we prove that it exists.

\tagline{Comparison with the projective graph}
Let $\Gamma_g$ be the closed graph in $\mathbb P^m\times\mathbb P^m$, and let $H_s,H_t$ be the source and target hyperplane classes. Then
\[
 D_i(g)=\deg\bigl([\Gamma_g]\cdot H_s^{m-i}H_t^i\bigr).
\]
Indeed, over an algebraic closure the graph contains a smooth dense open set over the common affine chart where $g$ is defined. At a fixed point of the graph, each hyperplane imposes one linear condition on its own coefficient vector. The incidence over a locus of dimension $e$ therefore has dimension $e-m$ plus the dimension of the coefficient space. The generic intersection thus lies in the smooth open set and has dimension at most zero. At each point of intersection the equations form a system of parameters in a regular local ring, so the intersection multiplicity is the local length. This gives the stated quotient calculation without any reducedness assumption.

Extension of the ground field commutes with forming the graph algebra $K[x,g(x)]$ by flatness. After adjoining the independent coefficients, scalar extension thus preserves the dimension of the finite section algebra. In particular all $D_i(g^n)$ are unchanged by extending the field.

\subsection{The product construction}
Sugimoto~\cite[Propositions~2.3 and~3.1]{S2} took the product of a three-dimensional map with its inverse. The five intermediate dynamical degrees of the resulting map of $\mathbb P^6$ are $\lambda,a\lambda,\lambda^2,a\lambda,\lambda$, with $\lambda$ transcendental and $a$ algebraic. Together they generate a field of transcendence degree one. Here we vary the map at a fixed index and use a product of identical blocks.

\begin{proof}[Proof of Theorem~\ref{thm:all} assuming Theorem~\ref{thm:five}]
Take $g_{j,k}$ to act as $f_j$ on each of $k$ disjoint blocks of five coordinates. We use the common affine chart to regard this tuple as a map of projective space. Combine two blocks at a time. On rational function fields the product automorphism acts by the given automorphism on each embedded factor. Indeed the two lists of images generate their respective subfields by the inverse substitutions, so together they generate the whole field. They are algebraically independent by transcendence degree. Restriction to the two subfields shows inductively that the $n$th iterate operates on each block by the $n$th iterate there.

\tagline{An upper bound at every iterate}
For any such tuple $v$ in dimension $r>0$ we use
\begin{equation}\label{eq:powerbound}
 D_i(v)\le r^r\max(1,\deg v)^i\qquad (0\le i\le r).
\end{equation}
To see the estimate, give the linear parts of the $r$ rows independent coefficients and consider their values as rational functions. The section rank is the field degree over these row functions, counted as zero when they are dependent. In the independent case adjoining the generic constant terms identifies the section with the generic fiber of the rows. For rows of individual presentation degrees bounded by $b_1,\ldots,b_r\ge1$, the field degree is at most $r^r\prod b_i$. Indeed, choose any finite linearly independent list over the field of the rows and clear the list's denominators. Multiply its members by all monomials in the rows of individual exponents at most $\lfloor M/b_i\rfloor$. The products are independent over the coefficient field. Clearing the common row denominators puts them in the polynomials of degree at most $rM+O(1)$. Comparing dimensions and letting $M$ increase gives the bound. Use $b_i=1$ on the source and $\max(1,\deg v)$ on the target.

If $\lambda_1(v)=a\ge1$, the right side of \eqref{eq:powerbound} applied to $v^n$ has $n$th root tending to $a^i$. No limit for the left side has been assumed.

\tagline{A product with one attaining term}
Consider two maps $v,w$ of dimensions $r,s$ with the same first dynamical degree $a\ge1$. Suppose that $\lambda_i(v)=a^i$ and $\lambda_j(w)=a^j$. Put $t=i+j$. For their product in Segre coordinates the section count at time $n$ is
\[
 S_t(n)=\sum_{\substack{0\le p\le r\\0\le t-p\le s}}
  \binom{r+s-t}{r-p}\binom{t}{p} D_p(v^n)D_{t-p}(w^n).
\]
The term $p=i$ bounds the sum below by $D_i(v^n)D_j(w^n)$. For an upper bound replace each degree by the right side of \eqref{eq:powerbound} in its own dimension. Every resulting summand has $n$th root tending to $a^t$. The sum is finite and has the same rate. For the ordinary projective graph of the concatenated tuple the comparison in Appendix~\ref{sec:graphfiltration} (p.~\pageref{sec:comparecounts}) gives
\[
 2^{-(r+s)}S_t(n)\le D_t((v\times w)^n)\le S_t(n).
\]
Taking roots gives $\lambda_{i+j}(v\times w)=a^{i+j}$.

\tagline{Conclusion}
Fix $j$ and set $a=\lambda_1(f_j)>1$. Begin with one block. When a new block is added to a product of $b$ blocks, the split $1+0$ keeps the first dynamical degree equal to $a$. The split $b+1$ gives the degree $a^{b+1}$ at index $b+1$. Relabeling the coordinates leaves the graph ranks unchanged. This proves both formulas by induction.

Substitution $T_j\mapsto T_j^k$ in a polynomial ring is injective since it multiplies every exponent vector by the same positive integer. Thus taking $k$th powers preserves algebraic independence over $\Q$. The resulting sequence is a transcendence basis of the field it generates over $\Q$. Embedding the values in $\mathbb C$ and extending scalars to the algebraic closure of $\Q$ in $\mathbb C$ preserves independence. Any field containing the sequence and these scalars therefore has transcendence degree at least $\aleph_0$ over them.
\end{proof}

\subsection{Further consequences}\label{sec:smaller}
The two identities of Theorem~\ref{thm:all} hold on the same map. For independence alone one can often lower the dimension. The following consequences use the graph comparison of Section~\ref{sec:graphchart}.

\begin{deduction}[Dimension bounds]
Over every field, birational self-maps of $\mathbb P^m$ realize an algebraically independent sequence of $k$th dynamical degrees over $\overline{\Q}$ for $m=7$ if $k=2$, $m=8$ if $k=3$, and $m=k+1$ if $k\ge4$. The last bound is optimal.
\end{deduction}
\begin{proof}
For $k\ge4$ append $k-4$ identity coordinates to $f_j$ on the affine chart, obtaining $F_j$ in dimension $m=k+1$. If a primitive tuple of degree $d$ has common denominator $Q$, adjoining numerators $z_\ell Q$ leaves it primitive and gives degree between $d$ and $d+1$. This applies to every iterate. Transposing the graph exchanges a birational map and its inverse, so
\[
 \lambda_k(F_j^{-1})=\lambda_1(F_j)=a_j.
\]
In dimension $k$ the top degree of a birational map is one.

For $k=2,3$ fix $j$, take an integer $b>a_j^{k-1}$, and use the polynomial automorphism
\[
 G(x)=(x_{k-1}^b-x_k,x_1,\ldots,x_{k-1}).
\]
The degree $d_n$ of the first entry of $G^n$ is $b^{\lceil n/(k-1)\rceil}$ for $n\ge1$. Indeed, setting $d_i=1$ for $i\le0$, induction gives $b d_{n-k+1}>d_{n-k}$, so the powered term determines $d_n$ and dominates the other entries. The inverse $(y_2,\ldots,y_k,y_k^b-y_1)$ has iterate degrees $b^n$. Thus $\lambda_1(G)=b^{1/(k-1)}$ and $\lambda_{k-1}(G)=b$ by transposition.

The section sum and comparison above apply also to blocks with different first degrees. In $f_j\times G$ the split $(1,k-1)$ has rate $a_j b$, and $(0,k)$ has rate one. For $2\le i\le k$, \eqref{eq:powerbound} bounds the upper exponential rate of the split $(i,k-i)$ by
\[
 a_j^i b^{(k-i)/(k-1)}
 =a_j b\,\bigl(a_j/b^{1/(k-1)}\bigr)^{i-1}<a_j b .
\]
Hence $\lambda_k(f_j\times G)=a_j b$. The nonzero integer factor may vary with $j$ without affecting algebraic independence.
\end{proof}

\tagline{Bounded degrees over the rationals}
For each fixed $k\ge1$, the same independence holds with bounded map degrees in dimension $7k$ over $\Q$. Take $k$ identical blocks from the seven-dimensional family of Theorem~\ref{thm:arithmetic}\textup{(i)} and multiply their denominators. The power identity applies unchanged. For $k\ge6$ one can instead pad to dimension $k+1$ and invert. The inverse formulas in Section~\ref{sec:eight} use a fixed number of rational operations of bounded degree, with the parameter entering only as a coefficient, so this family also has bounded degree.

\tagline{The size of the full field}
At each fixed $k$ the field generated over $\overline{\Q}$ by all $k$th dynamical degrees of dominant rational self-maps of projective spaces has transcendence degree exactly $\aleph_0$, even allowing every ground field and dimension. Theorem~\ref{thm:all} gives the lower bound. For countability compare Urech~\cite{U} and Nguyen~\cite[p.~4]{N}. In projective space each coefficient tuple descends to a finitely generated field over a prime field, preserving every graph degree by Section~\ref{sec:graphchart}. Each such field is countable. Up to isomorphism there are countably many, since each has the form $\operatorname{Frac}(K_0[x_1,\dots,x_n]/\mathfrak p)$ for a prime field $K_0$ and a finitely generated prime ideal $\mathfrak p$. Thus only countably many values occur.

\startsection{Pole orders and growth rates}\label{sec:renewal}
The same recurrence will give the dynamical degrees in Theorem~\ref{thm:all}, the arithmetic degrees in Theorem~\ref{thm:arithmetic} and the pairs used in Theorems~\ref{thm:renewal} and~\ref{thm:pair}. The key is that a zero of one denominator starts a new sequence of poles. The multiplicity of the zero scales every order in the new sequence.

In the function-field calculation let $u_n$ be the pole order of the observed coordinate at the initial pole, and let $B_n$ be the total weighted multiplicity of the new zeros at time $n$. The contribution at time $n$ from zeros born at time $j<n$ is $B_j u_{n-j-1}$. Thus, writing $U(z)=\sum_{n\ge0}u_nz^n$, we obtain
\[
 B_n=u_n+\sum_{j<n}B_j u_{n-j-1},\qquad
 \sum_{n\ge0}B_nz^n=\frac{U(z)}{1-zU(z)}.
\]
The first positive pole of this last series determines the growth rate. Varying the initial orders moves that pole. To prove independence we will approximate several such poles at once, with the errors controlled by a single power series.

\subsection{Birational feedback and the pole recurrence}
Take $m\ge2$ and polynomials $P_i$ in $m$ variables built from $1$ and the variables by addition and multiplication. Put
\[
        G_i(X)=\Big(\prod_{j=1}^m X_j\Big)P_i(X),\qquad
        D=m+\max_i\operatorname{size}(P_i).
\]
Here size is computed by assigning weight one to a variable and zero to the constant one, adding weights at products and taking their maximum at sums. It bounds the total degree in every characteristic. Starting with arbitrary weights $v_i$ instead gives the order map $\mathcal M(v)$ of the rows $G_i$. Each component is a maximum of linear forms with every coefficient at least one and row sum at most $D$.

For integer exponents $c_i>1$ put
\[
   v_0=c,\qquad v_{n+1}=\mathcal M(v_n),\qquad
   u_n=(v_n)_\nu,\qquad U(z)=\sum_{n\ge0}u_n z^n .
\]
Assume $c_\nu>D$ and that at every $v_n$ the arguments of each maximum arising from addition in the formulas are distinct. A strict comparison persists under positive scaling of the weights. The larger pole order therefore survives at every addition in every residue characteristic. Also $\|v_n\|_\infty\le\|c\|_\infty D^n$.
On affine $2m$-space consider the map
\begin{equation}\label{eq:feedback}
       X_i'=G_i(X)+Y_i+(1+X_\nu)^{-c_i},\qquad Y_i'=X_i
                  \quad(1\le i\le m).
\end{equation}
The map is birational over every field. Recover $X$ from $Y'$ and subtract the two known terms from $X'_i$ to obtain $Y_i$. We take the induced map on $\mathbb P^{2m}$.

Halburd~\cite{Halburd} computed degree growth by counting occurrences of special values and the poles they force. Takenawa~\cite{Takenawa} formulates this method in terms of divisors in higher dimension. Equations for the reciprocal dynamical degree of the form \eqref{eq:renewalroot} occur in the plane construction of Bell, Diller and Jonsson~\cite[p.~194]{BDJ} and in the birational construction of Bell, Diller, Jonsson and Krieger~\cite[Theorems~1.1--1.2]{BDJK}. Both constructions assume characteristic different from two. Here strict comparisons prescribe the pole orders in every characteristic and allow us to control the approximation errors at several roots simultaneously.
\begin{proposition}\label{prop:renewalroot}
The first dynamical degree of \eqref{eq:feedback} is the unique real number $\lambda>D$ satisfying
\begin{equation}\label{eq:renewalroot}
                      1=\sum_{n\ge0}u_n\lambda^{-n-1}.
\end{equation}
The points $X_i=2^{-c_i},\ Y_i=0$ over $\Q$ and $X_i=t^{c_i},\ Y_i=0$ over $k(t)$ have defined forward orbits and arithmetic degree $\lambda$. Here $k$ is any field and the function-field height uses degree units.
\end{proposition}
\begin{proof}
\tagline{Three settings for the same calculation}
Each place below carries its normalized discrete valuation. We count orders with the indicated weights.
\begin{enumerate}
\item Over $\mathbb Q$ take the stated point and use the finite primes, with weights $\log\ell$. The initial pole is at $2$. All real current coordinates stay positive, so every iterate is defined.
\item Over $k(t)$ take the stated point and use the places of the projective line, with weights their degrees. The initial pole is at infinity.
\item For the geometric calculation take independent variables $x_i,y_i$ over $k$, set $t=y_\nu$, and start at $X_i=x_i+t^{c_i},\ Y_i=y_i$. Use the prime divisors of the projective space of these variables with weights equal to their degrees. The hyperplane at infinity is the initial pole, of order $c_i$ in $X_i$ since $c_i>1$. Every $Y_i$ starts with pole order one.
\end{enumerate}
\tagline{Creation and propagation of poles}
Put $A_n=1+X_\nu(n)$. At the initial pole the current orders at time $n$ are $v_n$. Indeed the common product makes each new order strictly larger than every old one. The delayed term therefore never intervenes, and $A_n^{-c_i}$ vanishes there. Strictness in $G_i$ proves the assertion by induction. In particular $A_n$ is never identically zero in either function field.

At any other place the current and delayed variables remain regular as long as $A_n$ is a unit. At the first zero, say of $A_j$ with order $b>0$, the terms $G_i(X)+Y_i$ are regular while $A_j^{-c_i}$ has pole order $bc_i$. The next current vector thus has orders $bc$, with the delays still regular. Homogeneity gives orders $b v_{n-j-1}$ at every time $n>j$. In particular $A_n$ then has a pole, so this place can never contribute another zero. This accounts for all poles and counts each zero with its full multiplicity, even for inseparable factors.

\tagline{Counting zeros}
Let $B_n$ be the weighted sum of orders of zeros of $A_n$ at the places under consideration. For the two function fields set $a=1$ and $E_n=0$. Over $\mathbb Q$ put $a=\log 2$ and $E_n=\log(1+X_\nu(n))$. The product formula, or equality of the degrees of the zero and pole divisors, gives
\begin{equation}\label{eq:renewal}
                 B_n=a u_n+\sum_{j<n} B_j u_{n-j-1}+E_n .
\end{equation}
Over $\mathbb Q$, if $A_n=L_n/H_n$ is in lowest terms with $L_n,H_n>0$, then $B_n=\log L_n$ and the first two terms on the right of \eqref{eq:renewal} add to $\log H_n$. Thus the real correction is added, and $E_n\ge0$. It is $O(D^n)$ since the inverse powers have real size at most one and the logarithm of the maximum of one and all real coordinate sizes satisfies $h_{n+1}\le D h_n+O(1)$.

\tagline{The growth rate}
The function $rU(r)$ is continuous and strictly increasing for $0\le r<1/D$. It starts at zero and reaches at least one by $r=1/u_0$. Write $r$ for the unique solution of $rU(r)=1$ and $\lambda=1/r$. To estimate $B_n$ normalize \eqref{eq:renewal} by setting
\[
 p_i=u_i r^{i+1},\qquad F_n=(a u_n+E_n)r^n,\qquad b_n=B_n r^n .
\]
Then $p_i\ge0$, $p_0>0$, $\sum_{i\ge0}p_i=1$ and
\[
              b_n=F_n+\sum_{i<n}p_i b_{n-1-i}.
\]
The forcing terms $F_n$ are nonnegative, $F_0>0$ and $\sum_n F_n<\infty$. By induction $0<b_n\le\sum_{j\le n} F_j$. For the lower bound set $s_n=\sum_{i<n}p_i$. Each $b_n$ for $n\ge1$ is at least $s_n$ times the least preceding value. Since $s_n>0$ and $1-s_n=O((Dr)^n)$, the product $\prod_{n\ge1}s_n$ is positive. Consequently $B_n\asymp\lambda^n$.

\tagline{Recovering the height}
Write $V_n=\|v_n\|_\infty$. The delayed coordinates never increase the maximum at a pole. Each place belongs to at most one generation of poles. Hence the full height is
\[
           aV_n+\sum_{j<n}B_j V_{n-j-1}+J_n,
\]
where $J_n$ is zero in the two function fields and is the nonnegative real contribution $O(D^n)$ over $\Q$. The term $B_{n-1}V_0$ gives a lower bound of order $\lambda^n$ for $n\ge1$. Summing a geometric series of ratio $D/\lambda$ gives the matching upper bound. Taking $n$th roots yields the asserted arithmetic degrees.

\tagline{Recovering the projective degree}
In the third calculation the height of a tuple of rational functions is the projective degree of the associated rational map. For a homogeneous presentation $[F_0:\cdots:F_s]$ of equal degree with no common factor, each prime divisor $H$ has order zero in at least one entry. Thus
\[
       \max_{0\le i\le s}\{-\operatorname{ord}_H(F_i/F_0)\}
          =\operatorname{ord}_H F_0 .
\]
Summing with degree weights gives $\deg F_0$. Equivalently, clear denominators on the affine chart, remove common factors and homogenize to the maximum total degree. A common factor after homogenization would be a power of the homogenizing variable, which the entry of maximal degree excludes.

We have computed $\deg(f^n\circ\psi)$ with $\psi(x,y)=((x_i+y_\nu^{c_i})_i,y)$. The shear and its inverse have degree $M=\max_i c_i$. Substitution in a homogeneous presentation therefore gives
\[
      M^{-1}\deg f^n\le\deg(f^n\circ\psi)\le M\deg f^n.
\]
This proves the claimed limit for $f$ in its original dimension.
\end{proof}

\tagline{Different initial poles}
The same estimates apply when only the initial poles have a different evolution. Denote their total weighted contributions to the observed and maximal orders by $U_{*,n}$ and $V_{*,n}$. Suppose a zero of multiplicity $e$ still contributes $e u_i$ and $e V_i$ respectively after $i+1$ steps, with disjoint generations as above. For the zero masses and heights one then has
\begin{equation}\label{eq:initialpoles}
\begin{aligned}
 B_n&=U_{*,n}+E_n+\sum_{j<n}B_j u_{n-j-1},\\
 h_n&=V_{*,n}+J_n+\sum_{j<n}B_j V_{n-j-1}.
\end{aligned}
\end{equation}
If all six input sequences are nonnegative and $O(D^n)$, with $U_{*,0}+E_0>0$, $u_0>D$ and $V_0>0$, the proof applies with $F_n=(U_{*,n}+E_n)r^n$. It gives the same growth rate $1/r$ for both sequences on the left.

\startsection{Independent first degrees in dimensions six and five}\label{sec:ind}
The construction has two parts. First we use two integer registers to produce increasingly long intervals on which the pole orders evolve linearly. Then we vary the initial orders so that the roots of the resulting series move while the error of a linear continuation stays fixed. The order calculation works in every characteristic.

The six-dimensional family makes the mechanism particularly transparent. Increasing the common parameter $C$ by one adds $97^n$ to the observed order at time $n$. This shift changes the root but cancels from the remainder after linear continuation. The five-dimensional construction uses the same cancellation with one fewer delay variable.

\begin{theorem}[Six dimensions]\label{thm:independent}
There is an explicit sequence of birational maps $f_j$ of $\mathbb P^6$ over $\mathbb Q$, given by formulas that define birational maps in every characteristic, whose first dynamical degrees are algebraically independent over $\mathbb Q$. The same sequence of real numbers occurs after reduction to every prime field. Each is also the arithmetic degree of an explicitly specified rational point over $\mathbb Q$, and of a point over $\mathbb F_p(t)$ for every $p$.
\end{theorem}

\subsection{A two-register recurrence}
For a real number $x$ write $x_+=\max\{x,0\}$.
\begin{lemma}\label{lem:wait}
Let $(B,T)=(-1,4)$ initially. With $d=1$ held fixed, set
\[
 W=(6(B-T)+d)_+,\qquad B'=2B+W,\qquad
 T'=T-d-3(-T)_++4W.
\]
At a sequence of times $a\to\infty$ the state is $(-1,r)$ with $r\ge4$. For $b=a+r+1$ we have $W=0$ and $T\ge0$ on $[a,b)$, while $T=-1$ and $W=0$ at $b$. Moreover $b/a^j\to\infty$ for every fixed positive integer $j$.
\end{lemma}
\begin{proof}
From any reset $(-1,r)$ with $r\ge4$ the next $r+1$ steps double $B$ and decrement $T$. They end at $(-2^{r+1},-1)$. Write $Y=-B$, $u=-T$ at this point and number it by $k=0$. The subsequent states through $k=r+1$ are
\[
             Y_k=2^{r+1+k},\qquad u_k=(4^{k+1}-1)/3.
\]
Indeed $u_k/Y_k<2/3$ for $0\le k\le r$, so $W=0$ and the absolute values update by $Y'=2Y$, $u'=4u+1$. At $k=r+1$ one has $Y=4^{r+1}$ and $u=(4Y-1)/3$. Now $W=2Y-1$ and the next state is the reset $(-1,(8Y-11)/3)$. If $a_i,r_i$ denote the successive reset times and register values, we have
\[
 a_{i+1}=a_i+2r_i+3,\qquad
 r_{i+1}=\frac{8\cdot 4^{r_i+1}-11}{3}.
\]
In particular $r_{i+1}\ge2r_i$, so $a_{i+1}=O(r_i)$ by summing the previous lengths. The next interval has length $r_{i+1}+1$, which dominates every fixed power of $r_i$.
\end{proof}

\subsection{Separation of the reciprocal roots}
We compare the errors of algebraic approximations at distinct positive arguments. A common remainder with nonnegative coefficients makes the error at the smaller argument exponentially smaller. This forces a single term in a polynomial relation to dominate.

\begin{lemma}[Separation by a common remainder]\label{crit:sep}
Let $D>0$ and $z_1>\cdots>z_k>0$ with $Dz_1<1$. Consider a sequence of pairs of positive integers $(a,b)$ with $a\to\infty$ and $b/(a+1)^{k+1}\to\infty$. For each pair and each $i$, let $\alpha_{i,a}$ be a real root of a nonzero integer polynomial with degree $O(a+1)$ and coefficients bounded by $\exp(O(a+1))$. Suppose also that
\[
  0<\Delta_i:=\alpha_{i,a}-z_i\asymp_i R_a(z_i),
\]
where $R_a$ is a common power series with nonnegative coefficients, zero through degree $b$ and bounded in degree $n$ by $K D^n$ for a constant $K$ independent of $a$. Then the $z_i$ are algebraically independent over $\Q$.
\end{lemma}
\begin{proof}
For $i>j$, positivity gives
\[
          0<R_a(z_i)\le (z_i/z_j)^b R_a(z_j).
\]
Thus $\Delta_i=o(\Delta_j)$ and $\Delta_j\ll_j(Dz_j)^b$. Suppose a nonzero $P\in\Q[x_1,\ldots,x_k]$ of least total degree satisfies $P(\boldsymbol z)=0$. Let $j$ be the first index occurring in $P$. Its partial derivative $\partial_jP$ is nonzero in characteristic zero and has smaller degree, so $\partial_jP(\boldsymbol z)\ne0$. Taylor expansion in the variables occurring in $P$ gives, for $\boldsymbol\alpha_a=(\alpha_{i,a})_i$,
\[
 P(\boldsymbol\alpha_a)
       =\big(\partial_jP(\boldsymbol z)+o(1)\big)\Delta_j .
\]
This is nonzero for all sufficiently late intervals, with absolute value $O_P((D z_j)^b)$.

Clear the coefficients of $P$ to make it integral and let $d_P$ denote its total degree. For each $i$ let $l_i$ be the leading coefficient of the chosen integer polynomial for $\alpha_{i,a}$. Then $l_i\alpha_{i,a}$ is an algebraic integer, and the elementary root bound gives $|\sigma(\alpha_{i,a})|\le\exp(O_i(a+1))$ at every embedding $\sigma$. Hence
\[
         \gamma=\Big(\prod_i l_i\Big)^{d_P}P(\boldsymbol\alpha_a)
\]
is a nonzero algebraic integer with all conjugates bounded by $\exp(O_P(a+1))$. In the field $K_a=\Q(\alpha_{1,a},\ldots,\alpha_{k,a})$ we have $[K_a:\Q]=O((a+1)^k)$ and $|N_{K_a/\Q}(\gamma)|\ge1$. Bounding all factors except the given real embedding and dividing out the leading coefficients yields
\[
          |P(\boldsymbol\alpha_a)|\ge\exp(-O_P((a+1)^{k+1})).
\]
As $Dz_j<1$ and $b/(a+1)^{k+1}\to\infty$, the two bounds contradict each other. \end{proof}

\subsection{The six-dimensional map}
\begin{proof}[Proof of Theorem~\ref{thm:independent}]

Write $X=(X_0,X_B,X_T,X_d)$, and put
\[
 J=X_B(X_0X_TX_d)^{32},\qquad
 U_i=1+(X_0/X_T)^i(X_0/X_d),\qquad
 V=1+(X_B/X_T)^6(X_d/X_0).
\]
Define
\[
 \begin{aligned}
 G_0&=J U_3^3, & G_d&=G_0 X_d/X_0,\\
 G_B&=G_0 (X_B/X_0)^2 V, & G_T&=J(X_T/X_d) U_2^3 V^4.
 \end{aligned}
\]
These are polynomials with nonnegative integer coefficients, each divisible by the product of the four variables. The formulas are interpreted after clearing the displayed monomial denominators by multiplication, including on coordinate hyperplanes. Put $D=\max_i\deg G_i$ before reduction, so $D=97$. In a pole vector $v$ use differences $v_i-v_0$ to represent $B,T,d$ with no rescaling. The factors $U_i$ have orders $(-iT-d)_+$, and $V$ has order $W$, with strict choices since $T,B$ are integral and $d=1$. Writing $h_i=(-iT-d)_+$, the three new differences for $B,T,d$ are
\[
               2B+W,\quad T-d+3(h_2-h_3)+4W,\quad d.
\]
Since $h_3-h_2=(-T)_+$ when $T$ is integral and $d=1$, this gives the claimed update even at $T=0$. In a power of a binomial with unequal orders, the unique leading term comes from taking the same endpoint in every factor. Its coefficient is one, so reduction modulo a prime does not change the calculation. All choices are constant on $[a,b)$, and at $b$, where $T=-1$, the factor $U_3$ changes its maximizing choice in $G_0$.

Take $c=(C,C-1,C+4,C+1)$ for an integer $C>D+2$, and write $H_i=(1+X_0)^{-c_i}$. Use only two delay variables $L,M$ and the map
\[
 \begin{aligned}
 X'_0&=G_0+H_0, & X'_d&=G_d+H_d,\\
 X'_B&=G_B+H_B+L, & X'_T&=G_T+H_T+M,\\
 L'&=X_0, & M'&=X_T .
 \end{aligned}
\]
This is birational. Given the outputs, $X_0,X_T$ and all $H_i$ are known. Recover $X_d=X_0(X'_d-H_d)/(X'_0-H_0)$ and then $X_B$ from $G_0$, which is linear in $X_B$. The remaining equations give $L,M$. These operations are valid in every characteristic.

Every matrix of selected monomials has entries at least one by divisibility by the common product. At an existing pole of $X_0$ the $H_i$ vanish. A zero of $1+X_0$ of multiplicity $e$ where all coordinates are regular creates the scaled input $ec$. From then on each new current order exceeds every old order, so neither delay affects the calculation. We may therefore use Proposition~\ref{prop:renewalroot} with observed coordinate $0$. Take $X_i=2^{-c_i}$ over $\mathbb Q$ or $X_i=t^{c_i}$ over $\mathbb F_p(t)$, with $L=M=0$. For the projective degree use independent affine variables in place of $X_i,L,M$ and add $t^{c_i}$ to each current coordinate as in that proposition.

Write $u_n$ for the zeroth order at time $n$. Since $u_0=C$ and $u_n\le(C+4)D^n$, equation~\eqref{eq:renewalroot} gives
\[
 C\le\lambda_C\le C+4+D .
\]
Use consecutive exponents $C_j=D+2+j$ for $j\ge1$. Denote the corresponding map by $f_j$ and put $z_j=1/\lambda_{C_j}$. All these maps have the same register differences, hence the same reset intervals and maximizing choices.

\tagline{The first interval}
For $C=100$ the initial pole vector is $(100,99,104,101)$. At the first step the selected terms give
\[
 u_1=99+32(100+104+101)=9859,\qquad
 (B_1,T_1)=(-2,3).
\]
At time $5$ the time register is $-1$. The first discrepancy with the continuation that keeps the original choices occurs at time $6$. The next two resets are at times $11$ and $5468$, since $2\cdot 4+3=11$ and $11+2\cdot 2727+3=5468$. Only the asymptotic growth of these intervals will be used.

\tagline{Simultaneous approximation and separation}

Fix finitely many of the indices. Write $S_j(z)=\sum_{n\ge0}u_{j,n}z^{n+1}$ for the respective series. Here $v_{j,n}$ denotes the order vector starting at $c$ for $C=C_j$ and $u_{j,n}$ its zeroth coordinate. For one of the intervals $[a,b)$ in Lemma~\ref{lem:wait}, let $M$ now denote the matrix of maximizing rows on this interval. Continue the orders by applying $M$ at every step from $a$ onward. This gives
\[
       S_{j,a}(z)=\sum_{n<a}u_{j,n}z^{n+1}
                 +z^{a+1} e_0^{\mathsf T}(I-zM)^{-1}v_{j,a}.
\]
The continued orders are positive and bounded above by the actual orders. Indeed $M$ preserves coordinatewise inequalities and each of its rows occurs in the corresponding maximum. The order vectors agree through time $b$. At step $b$ the time register equals $-1$. The current order of $U_3$ is then two, while the frozen choice would still give zero. Thus the observed coordinate at time $b+1$ already strictly exceeds its linear continuation. The discrepancy in $G_0$ is exactly $3\cdot 2=6$, since the two order vectors at time $b$ still agree.

All rows have the same sum $D=97$ for every choice of branches. Indeed $J$ is homogeneous of degree $97$ and all the factors multiplying $J$ are homogeneous of degree zero. Hence adding one to $C$ adds $D^n$ to every entry at time $n$, both in the actual evolution and in the linear continuation. It follows that $z_{j+1}<z_j$ and that $R_a=S_j-S_{j,a}$ is independent of $j$.

Let $\alpha_{j,a}$ be the unique root of $S_{j,a}(z)=1$ in $(0,1/D)$. This root exists and is at most $1/C_j$ by the linear term. On $[0,1/C_j]$ we have
\[
 C_j\le S'_{j,a}(x)\le\frac{C_j+4}{(1-D/C_j)^2}.
\]
Since $S_j(z_j)=1$ by \eqref{eq:renewalroot}, the mean value theorem and the first discrepancy give
\begin{equation}\label{eq:sep}
  0<\alpha_{j,a}-z_j\asymp_j R_a(z_j),\qquad
  6z_j^{b+2}\le R_a(z_j)\ll_j (Dz_j)^b .
\end{equation}
The matrix denominator $\det(I-zM)$ cannot vanish for $|z|<1/D$ by the maximum row sum bound. Clearing it in $1-S_{j,a}(z)$ gives an integer polynomial with constant term one, degree at most $a+4$ and coefficients bounded by $\exp(O_j(a+1))$. Indeed the possible matrices form a finite set and $\|v_{j,n}\|_\infty\le(C_j+4)D^n$.

For our maps, restrict to any finite list, in order of increasing $C_j$. The coefficients of $R_a$ are bounded by those of the first series on the list. Equation~\eqref{eq:sep}, the cleared polynomial bound and Lemma~\ref{lem:wait} supply the other hypotheses of the \crit{}. Hence the $z_j$ are algebraically independent, as are their reciprocals.
\end{proof}

\Needspace{12\baselineskip}\subsection{The five-dimensional family}\label{sec:five}
\begin{proof}[Proof of Theorem~\ref{thm:five}]
Take $D=60$, $C=D+2+j$ for $j\ge1$, and $c=(C,C,C+100,C+1)$ in the order $0,Z,T,d$. Write $z=X_Z/X_0$, $t=X_T/X_0$, $d=X_d/X_0$, and set
\[
 g=z(t^{11}+t^3/d^2),\qquad A=X_0^D d^9,\qquad
 (G_0,G_Z,G_T,G_d)=A\big(g,g^4t,1+zt^{12}/d+zt^8/d^3,gd\big).
\]
Interpret these expressions as polynomials by multiplying out the monomial denominators. They are homogeneous of degree $D$. In particular $G_Z$ has terms with exponents $(4,13+8i,1+2i)$ on $(X_Z,X_T,X_d)$ for $0\le i\le4$, leaving exponent at least two on $X_0$. This divisibility by $X_0^2$ also holds in the other rows. Use one delay variable $L$ and put
\[
 X'_i=G_i+(1+X_0)^{-c_i}+\mathbf 1_{i=T}L,\qquad L'=X_0.
\]
The outputs give $X_0$, then $G_0,G_Z,G_d$. Recover $d=G_d/G_0$, then $g=G_0/A$, $t=G_Z/(Ag^4)$, and $z=g/(t^{11}+t^3/d^2)$. The equation for $X'_T$ gives $L$. This is a rational inverse in every characteristic.

\tagline{Strict comparisons}
Let $v$ be the vector of pole orders starting from $c$, and set $u=v_0$, $Z=v_Z-u$, $T=v_T-u$. The difference $v_d-u$ stays one. The update from the polynomial terms is
\begin{equation}\label{eq:fiveupdate}
 \begin{aligned}
 J&=Z+\max(11T,3T-2), & u'&=Du+9+J,\\
 Z'&=3J+T, & T'&=\max\{Q(T),-J\},
 \end{aligned}
 \qquad
 Q(T)=\begin{cases}T-1&T\ge0,\\5T-1&T<0.\end{cases}
\end{equation}
Indeed $J$ is the pole order of $g$, and $J+Q(T)=\max(Z+12T-1,Z+8T-3)$. The two internal comparisons have differences $8T+2$ and $4T+2$, neither of which vanishes at an integer. Since $J\equiv Z+T\pmod 2$, $Z$ stays even from its initial value zero and $J+Q(T)$ is odd. Thus the comparison with the constant in $G_T/A$ is strict as well. Each leading monomial has coefficient one, including the selected endpoint of $g^4$. The calculation persists in every characteristic, and a common multiple of the input orders multiplies each subsequent order by the same factor.

At an old pole the current orders stay positive. Each new order is at least twice the current order of $X_0$, hence exceeds the order of $L$, which is a previous $X_0$ after the first step. The inverse powers vanish there. At a new zero of $1+X_0$ of order $e$ with all coordinates regular, the next current orders are $ec$ and $L'$ is regular. In particular the maximum of the current orders dominates the delay at each age. These are the comparisons needed for the pole recurrence and the height calculation in Proposition~\ref{prop:renewalroot}, with output $0$. Take $L=0$ and $X_i=2^{-c_i}$ over $\Q$, or $X_i=\tau^{c_i}$ over $\mathbb F_p(\tau)$. For the degree calculation use $X_i=x_i+\tau^{c_i}$ with $\tau=L$ independent of the four $x_i$. This triangular change has a polynomial inverse. Here $L$ has pole order one at infinity initially, and the degree comparison by submultiplicativity uses the shear directly on affine five-space. The initial current coordinates are positive over $\Q$ and remain so, giving the real bound of Proposition~\ref{prop:renewalroot}.

\tagline{Long intervals}
Write $W=Z+3T$. At time $a=0$ we have $T=100$ and $J\ge0$. More generally suppose $T=r\ge100$ and $J\ge0$ at a time $a$. The next $r+1$ updates use $zt^{11}$ and $zt^{12}/d$. In fact, while these choices hold,
\[
                   T'=T-1,\qquad W'=3W+28T-3 .
\]
At the first step $Q(r)>0$ and $W\ge-8r$, so $W'\ge4r-3$. Thereafter $W$ at least triples while $T\ge1$, keeping $J=W+8T>0$. When $T=0$ we still have $J=W>1$, so this step also uses the indicated choices. At $b=a+r+1$ we obtain $T=-1$ and $W_b\ge (4r-3)3^r-3\ge3^r$.

Put $h=-T$ while $T<0$, so $J=W-2$. As long as $W>5h+3$,
\[
                h'=5h+1,\qquad W'=3W-16h-9 .
\]
Let $k$ be the number of these steps before the first failure. It is finite since $W$ grows at most by a factor three and $h$ at least by a factor five. While $W\ge25h$ we have $W'\ge2W$ and $h'\le6h$, so $W/h$ falls by at most a factor three. Starting at $W_b\ge3^r$ and $h_b=1$, the ratio after $i$ steps is at least $3^{r-i}$ for $0\le i\le r-3$, by induction since $3^3>25$. Thus $k\ge r-3$. At failure $h\ge5^k$.

The next step gives $T'=2-W$ and $W'=-h$. If $T'<0$, the following step has $T''=h+2$ and $W''=T'\ge-5h-1$, hence $J''\ge0$. If $T'\ge0$, then
\[
          T''=\max(T'-1,h-8T')\ge(h-8)/9,\qquad
          W''=3(J'+T'')+T'\ge T'.
\]
Thus $J''\ge0$ again. A new interval starts at $a_{\rm next}=a+r+k+3$ with $r_{\rm next}\ge(5^k-8)/9$. Inductively $a\le r$ since this gives $a_{\rm next}\le3k+9<r_{\rm next}$. As $k$ tends to infinity, $r_{\rm next}/a_{\rm next}^l\to\infty$ for each fixed positive $l$.

\tagline{Common remainders}
The matrices selecting monomials have nonnegative entries with row sums $D$. This suffices for the actual sequence to dominate the continuation with the choices on $[a,b)$ held fixed. At step $b$ the second term of $g$ exceeds the first in pole order by six, so the observed order at time $b+1$ already exceeds its continuation by six. All choices depend only on differences. Increasing $C$ by one adds $D^n$ to every entry at time $n$ in both evolutions. Consequently the reciprocal roots decrease strictly with $C$, and the remainders $R_a$ of the series $\sum_{n\ge0}u_n x^{n+1}$ are common to all $C$. The bound $u_n\le(C+100)D^n$ gives the same derivative estimate as in \eqref{eq:sep}, with $C+100$ in place of $C_j+4$. The continued matrix has size four and row sums $D$, so the same determinant calculation gives degree at most $a+4$ and coefficient bound $\exp(O_C(a+1))$. The \crit{} proves independence.
\end{proof}

Together with the product argument of Section~\ref{sec:powers}, this completes the proof of Theorem~\ref{thm:all}.

\startsection{Arithmetic degrees on one map}\label{sec:points}
The maps in Theorem~\ref{thm:all} vary with the parameter. For Theorem~\ref{thm:arithmetic} we put the parameter into the initial point and keep the map fixed. The two constructions use different ways of changing the pole orders. An integer coordinate delays a change in the recurrence. A root of unity suppresses a term at regularly spaced times.

Matsuzawa and Wang~\cite[Theorem~D]{MW} obtained a transcendental arithmetic degree for a dominant rational self-map of $\mathbb P^2$. For birational examples on $\mathbb P^3$, see Sugimoto~\cite[Corollary~1.4]{S1} and the argument of Long Wang recorded by Matsuzawa and Xie~\cite[Remark~4.3]{MX}. These existence results concern algebraic points.

Lesieutre and Satriano~\cite[Theorem~2]{LS} also use special fibers of a fixed birational map. Their sequence consists of algebraic arithmetic degrees. In part~\textup{(i)} the points are rational and the degrees are algebraically independent. Thus finiteness fails even under the bounded field degree condition of~\cite[Remark~5(2)]{LS}. Since $q$ is fixed along each orbit, the points lie in proper invariant fibers. The condition on fibrations in~\cite[Remark~5(1)]{LS} and the assertion for dense orbits in~\cite[Conjecture~6(d)]{KS} remain separate questions.

\subsection{Rational points in dimension eight}\label{sec:eight}
\begin{proof}[Proof of Theorem~\ref{thm:arithmetic}\textup{(i)}]
Use the formulas of Theorem~\ref{thm:five} with $D=60$, $C=400$, and write $H_i=(1+X_0)^{-c_i}$. Adjoin a parameter $q$ fixed by the map and variables $X_s,W$. In the order $0,Z,T,d,s$ use
\[
         c=(C,C+508,C-101,C+1,C+3).
\]
Add $A(X_s/X_0)^{34}$ to $G_T$, with $A=X_0^D d^9$ as in that theorem. Set
\[
 X_s'=G_0\frac{X_s W^4}{X_0^5}+H_s,\qquad
 W'=(W+X_0)G_0/X_0-qH_0.
\]
Keep the four original equations, with the modified $G_T$, and $L'=X_0$. All terms outside the $H_i$ are polynomial of degree at most $D$ on a fiber. In particular the added term is $X_0^{17}X_d^9X_s^{34}$, and $G_0$ is divisible by $X_0^5$. Recover $X_0,X_Z,X_T,X_d$ as before without using $X'_T$. The last equation recovers $W$ linearly and the other recovers $X_s$, after which $X_T'$ gives $L$. This inverse is rational on the dense open where the divisions are defined, both on each fiber and with $q'=q$ adjoined.

For the forward map clear the common denominator $(1+X_0)^{908}$. The cleared numerator of $X_Z'$ is congruent to one modulo this denominator. Thus no nonconstant polynomial divides every entry. Homogenizing at the largest degree gives a primitive tuple, regular on the affine chart wherever $1+X_0\ne0$, including at $W=0$.

\tagline{A delay controlled by one additional coordinate}
Suppose $1+X_0$ has a zero of order $e$ at a place where all coordinates are regular and the residue characteristic is zero or greater than $q$. At the next time, called age zero, the five current orders are $ec$. Use $w=-\operatorname{ord}$, $w(0)=-\infty$, and set
\[
       u=w(X_0)/e,\qquad s=(w(X_s)-w(X_0))/e,
\]
with $Z,T$ the analogous normalized differences. At birth $W'+qX'_0$ is regular and $w(X'_0)=Ce$, so $W/X_0\equiv-q\bmod\mathfrak m^e$ at age zero. The update gives
\[
 \frac{W(n)}{X_0(n)}\equiv n-q\pmod{\mathfrak m^e},\qquad
 \frac{W'}{X'_0}-\left(\frac W{X_0}+1\right)
       =-\left(q+\frac W{X_0}+1\right)\frac{H_0}{X'_0}.
\]
Here $n$ denotes age. The update for $G_0$ is unaffected by $X_s$, so the second identity propagates the congruence as soon as $w(X'_0)\ge e$.

We verify the order bounds and choices simultaneously. Start with $s=3$ and $(Z,T)=(508,-101)$. While these hold, $J=203$ and $J+Q(T)=-303$. In $G_T/A$ the new term has normalized order $34s=102$, strictly greater than the other orders. Thus $Z'=3J+T=508$, $T'=102-J=-101$. The other three choices are strict by \eqref{eq:fiveupdate}. When $s\le-1$ the added term lies strictly below the constant and all four updates are those of \eqref{eq:fiveupdate}, with the same parity invariant. In either regime each selected original monomial has degree $D$, and the order of $G_T$ is at least that of $A$. Hence the minimum of the four original orders, initially at least $299e$, grows by at least a factor $D$. Each row is also divisible by $X_0^2$, so the delay never affects the leading order.

For the remaining coordinate, the polynomial term has order
\[
 w\big(G_0 X_sW^4/X_0^5\big)
       = w(X'_0)+es+4w(W/X_0).
\]
For $n<q$ the congruence gives a unit, so $s=3$ persists. At $n=q$ the ratio vanishes to order at least $e$. The polynomial term then has order at most $w(X'_0)-e$, and $H_s$ vanishes, giving $s'\le-1$. Whenever $s\le-1$, integrality of $W/X_0$ gives
\[
 w(X_s')\le\max\{w(X'_0)-e,w(H_s)\}=w(X'_0)-e.
\]
This includes $W=0$ and any cancellation in the sum. This closes the induction. After exactly $q+1$ updates the added term ceases to affect the first four coordinates. Starting from $(508,-101)$ their next two states are
\[
                 (508,-203),\qquad (-512,103).
\]
At the latter state $J=621>0$, so the long intervals of Theorem~\ref{thm:five} apply.

\tagline{Heights and degrees}
For integer $q\ge2$ start with $m=q!$, $L=W=0$, and $X_i=m^{-c_i^*}$, where
\[
                c^*=(C,C,C+100,C+1,C-1).
\]
The factorial makes every prime $p\le q$ an initial pole. At these primes $s=-1$ initially and $W/X_0$ is integral, so the unmodified evolution from $(0,100)$ applies forever. Hence $1+X_0$ always has a pole there. Every new pole therefore has residue characteristic greater than $q$, making $n-q$ a unit at each age $0\le n<q$ as required by the delay. Over the reals the current $X_i$ stay positive, since $W$ enters their equations only through its fourth power. For the degree calculation on a fiber use the initial shear $X_i=x_i+L^{c_i^*}$ with $x_i,W,L$ independent. This substitutes only in the initial tuple. The lag then evolves by $L'=X_0$. The shear and its inverse have degree $500$, so precomposing an iterate changes its degree by a factor between $1/500$ and $500$. At infinity $W/X_0$ is integral and $s=-1$, so the same initial evolution applies. Write $u_n(q)$ for the normalized order of $X_0$ from a new pole and $u_n^*$ for the initial evolution. In both calculations the first four orders are bounded by $908eD^n$ at age $n$, since $w(X_s)\le w(X_0)+3e$ and while $s=3$ the difference $Z=508$ makes $w(X_s)\le w(X_Z)$. The ratio $W/X_0$ is integral. Thus neither extra coordinate increases the maximum order. At the initial pole of the shear the same bounds hold with $e=1$. The real logarithmic sizes are $O_q(D^n)$ by the polynomial degree bound, $0<H_i\le1$ and positivity of the $X_i$. Adjoining the fixed integer $q$ increases the logarithmic height by at most $\log q$. Equation~\eqref{eq:initialpoles} now applies with initial contribution $(\log m)u_n^*$ or $u_n^*$, respectively. Both degrees are $1/z_q$, where $S_q(x)=\sum_{n\ge0}u_n(q)x^{n+1}$ and $S_q(z_q)=1$.

\tagline{Strict increase and separation}
Compare parameters $q$ and $q+1$. Their first four normalized orders agree through age $q+1$. At age $q+2$ only the $T$ coordinate differs, increasing by $102$ for the larger parameter. Both evolutions now follow the original four polynomial rows, each a maximum of linear forms with nonnegative coefficients. Thus $u_n(q+1)\ge u_n(q)$ for every $n$. At age $q+2$ the respective $J$ values for $q$ and $q+1$ are $-103$ and $203$, so
\[
                    u_{q+3}(q+1)-u_{q+3}(q)=306 .
\]
Consequently $z_{q+1}<z_q$.

Measure time from age $q+1$, the first state with $s\le-1$. The vectors of four orders then agree across inputs up to a common additive shift. It is multiplied by $D$ at each step, both for the actual choices and when continuing a long interval $[a,b)$ linearly. The resulting remainders are $x^{q+1}R_a(x)$ with a common nonzero series of nonnegative coefficients, by the same discrepancy of six as in Theorem~\ref{thm:five}. Here $a,b$ are measured from age $q+1$. For each fixed $q$, the prefix adds only $q+1$ to the starting index of the continuation, and evaluation at $z_q$ introduces the constant factor $z_q^{q+1}$. This factor is positive and independent of $a$, so the common remainder comparison gives the hypotheses of the \crit{}.
\end{proof}

\begin{deduction}[The limit in dimension eight]
The arithmetic degrees of Theorem~\ref{thm:arithmetic}\textup{(i)} increase to the larger root of
\[
                  \lambda^2-461\lambda+248=0 .
\]
\end{deduction}
\begin{proof}
For every fixed number of steps, taking $q$ sufficiently large keeps $J=203$ throughout those steps. By \eqref{eq:fiveupdate} the limiting orders satisfy $u_0=400$ and $u_{n+1}=60u_n+212$. Thus
\[
 U_\infty(z)=\sum_{n\ge0}u_n z^n
     =\frac{400-188z}{(1-z)(1-60z)} .
\]
The bound $u_n(q)\le908\cdot60^n$ gives uniform convergence of $S_q(z)$ to $zU_\infty(z)$ on $[0,1/400]$. Each series increases strictly from zero to a value greater than one there. Hence $z_q$ converges to the unique crossing of $zU_\infty(z)=1$ in this interval. Its reciprocal is the root greater than $400$.
\end{proof}

\Needspace{10\baselineskip}\subsection{Cyclotomic points in dimension seven}\label{sec:one-map}
\begin{proof}[Proof of Theorem~\ref{thm:arithmetic}\textup{(ii)}]
Use the map of Theorem~\ref{thm:five} at $C=200$. Adjoin variables $s,w$ with $s'=s$, $w'=sw$, and multiply each inverse power $(1+X_0)^{-c_i}$ by $2-w-w^{-1}$. The inverse recovers $s=s^\prime$ and $w=w^\prime/s$, then proceeds as before. For each $q=3^j$, $j\ge1$, start at
\[
 s=w=\zeta_q,\qquad X_i=3\cdot 2^{-c_i},\qquad L=0,
\]
where $\zeta_q$ is a primitive $q$th root of unity. The fixed coordinate $s$ generates the full field of definition of the point, since all the remaining coordinates belong to $\Q(\zeta_q)$. Thus in dimension seven the point degrees $[\Q(\zeta_q):\Q]=2\cdot3^{j-1}$ are unbounded. As $w(n)=\zeta_q^{n+1}$, the multiplier $-(w-1)^2/w$ vanishes exactly at times $n\equiv -1\pmod q$. Call the other times active. In every complex embedding the multiplier is real in $[0,4]$, so the current coordinates stay positive. At places over $3$ all current coordinates remain in the maximal ideal by induction. Indeed, every $q$th root of unity reduces to one, so the multiplier reduces to zero, $1+X_0$ stays a unit and the delay stays in the maximal ideal. At all other finite places the multiplier is a unit at active times, since reduction is injective on roots of unity of order prime to the residue characteristic.

Write $u_n$ for the order of the zeroth coordinate in the evolution from $c$, and put $K=\Q(\zeta_q)$. For the finite zeros use
\[
 B_n=\frac1{[K:\Q]}\sum_{\mathfrak p}
    \max(0,\operatorname{ord}_{\mathfrak p}(1+X_0(n)))\log N\mathfrak p.
\]
The proof of Proposition~\ref{prop:renewalroot} gives
\[
 B_n=(\log 2)u_n+E_n+\sum_{\substack{0\le t<n\\t\ \mathrm{active}}} B_t u_{n-t-1},
 \qquad 0\le E_n=O(D^n).
\]
At a prime above $2$ the initial orders are $c$ times the ramification index, giving total weight $\log 2$. Zeros at an inactive time create no poles since that entire rational summand vanishes on the orbit. Such a prime may give another zero later. Only its zeros at active times contribute to the convolution. Once an active zero creates a pole, it persists even through inactive times. The product formula now gives the stated recurrence with $E_n$ the mean of $\log(1+\sigma(X_0(n)))$ over embeddings $\sigma$ of $K$. The real estimate follows from the bounded multiplier and positivity.

Index the active residues by $I_q=(\Z/q\Z)\setminus\{0\}$, assigning time $n$ to $n+1\bmod q$. Let $P_{q,k}$ have entry one at $(i,j)$ if $i-j=k\bmod q$ and zero elsewhere. Set
\[
             A_q(x)=\sum_{k\ge1}u_{k-1}x^k P_{q,k}.
\]
The entries converge for $|x|<1/D$. They are positive and strictly increasing for $0<x<1/D$. At $x=1/80$ every row sum exceeds one. Indeed, at least one of the predecessors of lag one or two is active, and $u_0=200$, $u_1=60\cdot200+9+11\cdot100=13109$.

\tagline{The crossing}
There is a unique $z=z_q\in(0,1/80)$ at which $A_q(z)$ has positive right and left eigenvectors $r,\ell$ of eigenvalue one. Here is a direct argument. Minimize $x\in[0,1/80]$ subject to $A_q(x)v\ge v$ for some $v\ge0$ with coordinate sum one. Compactness gives a minimum, positive since $A_q(0)=0$ and strictly below $1/80$ by the row sums. If any coordinate inequality is strict, $w=A_q(x)v$ is positive and $A_q(x)w>w$ in every coordinate. Normalizing $w$ and decreasing $x$ slightly contradicts minimality. Thus $r=v$ is a positive eigenvector. The transpose has a nonzero real eigenvector of eigenvalue one. Taking coordinatewise absolute values gives a vector $\ell\ge0$ with $A_q(x)^{\mathsf T}\ell\ge\ell$. Pairing with $r$ forces equality, hence positivity. Pairing the left vector at one crossing with the right vector at another proves uniqueness by strict increase.

Lift $r$ to the active residues modulo $3q$ by repeating it on residues nonzero modulo $q$ and assigning zero to the others. At $z_q$ the new matrix sends this vector to itself on the first set of rows, since each lag has a unique possible predecessor. The two remaining rows give strictly positive entries. Pairing with the positive left vector at $z_{3q}$ gives $z_{3q}<z_q$.

\tagline{Growth without a pole expansion}
Extend $r$ periodically to all integers by $r_n=r(n+1\bmod q)$ at active times and $r_n=0$ otherwise. For active $n$ put
\[
 Y_n=\frac{B_n z^n}{r_n},\quad
 g_n=\frac{((\log 2)u_n+E_n)z^n}{r_n},\quad
 W_{n,k}=u_{k-1}z^k\,\frac{r_{n-k}}{r_n}\quad(k\ge1).
\]
The infinite row sum of $W$ is one. The tail for $k>n$ is at most $T_n=C_q(60z)^n$ by the geometric bound on $u$ and finiteness of the active residues. We have
\[
           Y_n=g_n+\sum_{1\le k\le n,\ n-k\ \mathrm{active}} W_{n,k}Y_{n-k}.
\]
The positive terms $g_n$ are summable. By induction $Y_n$ is bounded above by their sum through time $n$. For a lower bound let $h_n=1+2\sum_{j>n}T_j$. For large $n$ we have $h_{n-1}\le2$, whence
\[
 \sum_{1\le k\le n}W_{n,k}h_{n-k}
 \ \ge\ h_{n-1}(1-T_n)\ \ge\ h_n .
\]
Choose $c>0$ so that $Y_n\ge c h_n$ on the finitely many earlier active indices. Induction proves the same inequality at every active time. Thus $B_n\asymp_q z^{-n}$ there.

Write $V_n$ for the maximum current order at age $n$. The finite height is
\[
          (\log 2)V_n+\sum_{\substack{0\le t<n\\ t\ \mathrm{active}}}B_t V_{n-t-1}.
\]
This is $O_q(z^{-n})$ since $V_n\le300D^n$ and $Dz<1$. Each $n\ge2$ has an active predecessor at distance one or two, giving the lower bound of the same order. The clock coordinates have absolute value one at every place and the archimedean height is $O(D^n)$. The coordinate field stays equal to $K$, since $s$ retains $\zeta_q$. The arithmetic degree is therefore $z_q^{-1}$.

\tagline{Polynomial approximations}
On a long interval $[a,b)$ as in Theorem~\ref{thm:five}, freeze the maximizing choices from age $a$ onward. Denote the continued orders by $v_n$, the corresponding matrix by $A_{q,a}$ and its crossing by $\alpha=\alpha_{q,a}$. Take $a>0$ so the first two terms are unchanged. The continuation has positive integral coefficients with $v_n\le u_n$. The same crossing argument applies.

For the shift $T$ on sequences, the continued tail from age $a$ satisfies the recurrence with polynomial
\[
 (T-60)(T-3)(T-1)^2=T^4-65T^3+307T^2-423T+180,
\]
by the frozen four-row update. Each factor $T-c$ divides $T^q-c^q$. The resulting recurrence in $T^q$ still holds after multiplication by any $q$-periodic mask. Hence
\[
      (1-60^q x^q)(1-3^q x^q)(1-x^q)^2\big(I-A_{q,a}(x)\big)
\]
is an integer polynomial matrix with constant term $I$ and entry degrees at most $a+4q$. Each coefficient is a sum of a bounded number of terms of size $O_q(60^{a+4q})$. Its determinant vanishes at $\alpha$, has constant term one, and has degree and logarithmic coefficient bound $O_q(a+1)$ by expansion. In particular $\alpha^{-1}$ is an algebraic integer.

\tagline{One remainder for all periods}
Normalize $\ell$ at $z$ and a positive right vector $r_a$ at $\alpha$ to have coordinate sums one. Put $d_k=\ell^{\mathsf T}P_{q,k}r_a$. Pairing the two eigenvector equations gives
\[
       \sum_{k\ge1}d_k u_{k-1}z^k
        =\sum_{k\ge1}d_k v_{k-1}\alpha^k .
\]
For the shift $j\mapsto j+k$ modulo $q$, only $j=0$ and $j=-k$ can be excluded. Thus at least $q-2$ entries of $P_{q,k}$ are one, so every $d_k$ is positive. Thus $\alpha>z$ by the strict discrepancy of the continuation. Each matrix entry at its crossing is at least $z^q$, by taking one lag in $[1,q]$. The eigenvector equations then give a lower bound $z^q$ for every coordinate of both vectors. In particular $z^{2q}\le d_k\le1$.

Subtract $\sum d_k v_{k-1}z^k$ from the two sides. The left side lies between $z^{2q}R_a(z)$ and $R_a(z)$, where
\[
                   R_a(x)=\sum_{k\ge1}(u_{k-1}-v_{k-1})x^k .
\]
The right side is at least $z^{2q}(\alpha-z)$ from the first term and at most $4800(\alpha-z)$, since $\sum_{k\ge1}300k(60/80)^{k-1}=4800$. Hence
\[
       \frac{z^{2q}}{4800}R_a(z)\le\alpha-z\le z^{-2q}R_a(z).
\]
The same nonzero remainder works for every $q$. The comparison constants may depend on $q$ because we test only finitely many periods at a time. The crossings $z_q$ decrease strictly, so their inverses increase strictly. For any fixed list of $k$ periods, $b/(a+1)^{k+1}\to\infty$. The \crit{} now proves algebraic independence.
\end{proof}

\startsection{Undecidable comparisons of first dynamical degrees}\label{sec:classification}
Theorems~\ref{thm:renewal} and~\ref{thm:pair} use the same program and the same recurrence for the waiting times. In the first construction a visit to the output state stops the clock. In the second the clock continues. This change keeps both degrees transcendental and lets one output bit determine whether the two degrees are equal or algebraically independent.

In Xie's example~\cite[Example~1.2]{X}, a coefficient of a polynomial on $\mathbb P^1$ is itself defined by the answer to a halting problem. Here the equations and points are computable from the program and its input. Xie's algorithm~\cite[Remark~1.3 and Theorem~1.4]{X} then gives arbitrarily small certified intervals for the dynamical degrees. Disjoint intervals witness a strict inequality, but overlap at any finite precision need not certify equality. We compute the arithmetic degrees directly, without a density hypothesis on the orbits.

A set is \emph{computably enumerable} (c.e.) if it is the domain of a partial computable function. It is \emph{c.e.-complete} here if it is c.e. and every c.e. set reduces to it by a total computable injection. We use co-c.e.-complete for the complements of such sets. Use the enumeration of partial recursive programs given by \textsf{Nat.Partrec.Code} in mathlib 4.19.0. Write $H$ for the set of $n$ for which the program with code $n$ halts on input zero. Each natural number decodes to a program. We use bounded evaluation and syntactic specialization, recalled below.

\subsection{Encoding a computation by pole orders}\label{sec:registers}
Moosbrugger~\cite[Theorem~1 and Corollary~2]{M} proves that for a fixed polynomial map and two fixed coordinates it is undecidable, given the initial integer point, whether one coordinate ever exceeds the other. That simulation uses logarithms of positive integers, for which addition realizes a maximum up to bounded error. We encode halting in an asymptotic growth rate. The summands have distinct pole orders, so their sum realizes the maximum exactly.

A counter machine has finitely many states and a fixed finite list of nonnegative integer counters. Each instruction jumps, increments a counter and jumps, or tests a counter for zero and decrements it in the positive case. We use a fixed machine with one input counter and a designated state $r$. On input $n$ the machine visits $r$ exactly once if program $n$ halts on zero, and never otherwise. The proof of Theorem~\ref{thm:decisionexact} below constructs this machine from bounded program evaluation. To handle a general program and input, compile the input into the program.

Write $z$ for the list consisting of the counters, one indicator per state and a register fixed at one. We use integer linear combinations and maxima whose two arguments have distinct values. For an integer $u$ and bits $b,v$, the formulas
\[
 u_+=\max(0,3u-1)-\max(0,2u-1),\qquad
 bv=\max(0,v+4b-2)-2b
\]
have this property. For a nonnegative counter, $u_+-(u-1)_+$ detects positivity. Multiplying this bit by the state indicator selects the positive branch. Subtraction from that indicator selects the zero branch. Sum the incoming branch indicators to obtain each new state indicator, and add the signed increments to the old counters. This implements one instruction. In the clocked variant we add signed integer registers and use the same strict comparisons.

\begin{lemma}[Encoding by pole orders]\label{lem:simheight}
Suppose a fixed list of updates by integral linear combinations and maxima starts at integral values and all comparisons along the calculation are strict. There are pairs of coordinates $X_{j,+},X_{j,-}$ and fixed polynomials $P_i$ with nonnegative integral coefficients such that the following polynomial automorphism over $\mathbb Z[1/2]$ records the calculation. Here $m$ counts the current coordinates, including both signs, and $Y$ denotes the delays.
\begin{equation}\label{eq:machinehenon}
 X_i'=G_i(X)+Y_i/2,\qquad
 G_i(X)=\Big(\prod_{k=1}^m X_k\Big)P_i(X),\qquad Y_i'=X_i.
\end{equation}
Start with $X_i=2^{-c_i}$ and $Y=0$, where $c_{j,+}-c_{j,-}=z_j(0)$ and every $c_i$ is sufficiently large. At time $n$ the two pole orders at $2$ for register $j$ differ by $2^n z_j(n)$. All these orbits stay in a fixed real box inside $[0,1]^{2m}$.
\end{lemma}
\begin{proof}
Replace each additive constant by the corresponding multiple of the unit register. Compile twice each update, so that multiplication of all input differences by $2^n$ gives the desired scaling at the next step. Represent zero by $(1,1)$, a register by its pair, addition by componentwise multiplication and negation by exchanging the entries. For the maximum use
\[
              ((U,V),(W,Z))\longmapsto(UZ+WV,VZ).
\]
If $w$ is minus the valuation, the two summands have unequal orders when $w(U)-w(V)\ne w(W)-w(Z)$. Thus the difference of output orders is the larger input difference. These rules give the rows $P_i$ and keep track of the two individual orders before expansion.

At the initial point all current orders exceed one. Since $m\ge2$, their sum exceeds their maximum by at least two. The common product in every $G_i$ therefore makes its order strictly greater than both the old maximum and the order of the delayed term. Induction proves the order identities. The common product adds the same quantity to each member of a pair. For the real bound choose $0<\epsilon<1/2$ with $\epsilon^m\max_i P_i(1,\ldots,1)\le\epsilon/2$, then take all $2^{-c_i}\le\epsilon$. The cube of side $\epsilon$ is invariant. Finally $X=Y'$ and $Y_i=2(X_i'-G_i(Y'))$ give the inverse.
\end{proof}
\subsection{Algebraicity and linear continuation}\label{sec:norm}
Here is the estimate used for a continuing clock. Let $[a,b)$ run through intervals with $a\to\infty$ and $b/a\to\infty$ on which the order vector advances by a fixed matrix $M$ from a finite list. The matrix may depend on the interval. Continue linearly forever from $a$, obtaining
\[
 S_a(z)=\sum_{n<a}u_n z^{n+1}
             +z^{a+1} e_\nu^{\mathsf T}(I-zM)^{-1}v_a .
\]
The true series $S(z)=zU(z)$ dominates the continuation coefficientwise because the chosen row is one of the linear forms in the maximum. A difference in any coordinate propagates after one step to all coordinates by positivity of the matrix. In the continuing clock a difference must occur. Otherwise the reset indicator multiplied by $2^n$ would be an eventual linear recurrence with arbitrarily long zero runs and infinitely many nonzero terms, contradicting Cayley--Hamilton.

At $z=1/\lambda$ this gives $0<1-S_a(z)=O((Dz)^b)$. The determinant of $I-zM$ is nonzero there since the row sums are at most $D$. Clearing it gives a nonzero value at $z$ of an integral polynomial of degree $O(a+1)$ with coefficients bounded by $\exp(O(a+1))$. If $z$ were algebraic, choose a fixed positive integer $l$ such that $lz$ is integral. For a polynomial of degree $m$, multiplying the value by $l^m$ gives a nonzero algebraic integer in $\Q(z)$. Its conjugates have size at most $\exp(O(a+1))$. Its norm has absolute value at least one, so the original value is at least $\exp(-O(a+1))$ in absolute value. This contradicts $b/a\to\infty$.

\Needspace{17\baselineskip}\subsection{Two families with one varying exponent}\label{sec:families}
\begin{theorem}[One varying exponent]\label{thm:decisionexact}
There are two families of pairs of birational maps of the same projective space, defined over every prime field. In each family the input $n\ge0$ changes just one entry $C+n$ of the exponent vector in \eqref{eq:feedback}. The pair uses two fixed choices of the observed coordinate. Its first dynamical degrees $\lambda_+,\lambda_-$ are independent of the field and are realized as arithmetic degrees at the points of Proposition~\ref{prop:renewalroot}. In both families $\lambda_+>\lambda_-$ on $H$ and $\lambda_+=\lambda_-$ off $H$.

\begin{center}
\normalfont\small
\begin{tabular}{@{}lll@{}}
\toprule
Family & $n\notin H$ & $n\in H$\\
\midrule
First & One transcendental value & Two distinct algebraic integers\\
Second & One transcendental value & Two algebraically independent values\\
\bottomrule
\end{tabular}
\end{center}
In particular both degrees in the second family are always transcendental.
As predicates of $n$, strict comparison in either family, algebraicity and integrality over $\Z$ of either degree in the first, and independence in the second are c.e.-complete. The complementary tests, including equality, are co-c.e.-complete.
\end{theorem}

\begin{proof}
\tagline{Input and finite control}
The bounded evaluator of Carneiro~\cite[\S\S5.1--5.2, Figure~6]{Carneiro} is primitive recursive jointly in the bound, the program and the input. The predicate that code $n$ has returned a value on zero within bound $k$ is primitive recursive in $(n,k)$, and some bound succeeds exactly on $H$. For a c.e. set $A$, fix a two-argument program halting exactly when its first argument belongs to $A$. To specialize that argument to $m$, form the composition of this fixed code with the pairing of a constant code for $m$ and the identity code. This operation is computable, and the numeral can be read back from the syntax. It is therefore injective even when two resulting programs compute the same partial function. This proves completeness of $H$. By undecidability of halting, its complement is not c.e.

To implement this search, use increment, zero test with conditional decrement, sequencing and loops. To copy a register, transfer to a cleared destination and temporary register, then restore from the temporary register. Iteration gives addition and multiplication. Pair $(x,y)$ as $x^2+x+y$ for $y\le x$ and $y^2+x$ otherwise. To invert a code $m$, find $a=\lfloor\sqrt m\rfloor$ by bounded search and put $b=m-a^2$. Return $(b,a)$ if $b<a$ and $(a,b-a)$ otherwise. Composition uses fresh temporaries. Primitive recursion stores the running value and index and counts down a copy of the iteration bound.

Translate the bounded evaluator in this way and try successive bounds until success. Each subprogram has an entry and exit. Sequencing connects the first exit to the next entry, and a loop connects its body back to the test. Induction on the program gives a path to the exit for each terminating run. Conversely, splitting a finite path at these connections recovers a terminating run, by induction on path length for loops. Use a fresh initial state and a separate final exit $r$. Send $r$ to a sink with a self-loop, and adjoin an unreachable state $q_0$. Only the input counter varies. The machine visits $r$ once on $H$ and never otherwise.

\tagline{Two choices of a stopping state}
Choose $q=r$ in the first family and $q=q_0$ in the second. Starting with $B=-1$, $T=4$, $\rho=0$, use the update
\[
\begin{aligned}
 W&=(6(B-T)+1)_+, & g&=(6(B-T)+2)_+-W,\\
 B'&=2B+W, & T'&=T-1-3(-T)_++4W+\mathbf1_{\{\mathrm{state}=q\}},\qquad \rho'=g .
\end{aligned}
\]
Since $B-T$ is integral, the two positive parts defining $g$ differ by one if $B\ge T$ and vanish together otherwise. Hence $g=\mathbf1_{\{W>0\}}$. Perform a single machine instruction if $g=1$ and hold the configuration otherwise. All tests can be made strict. Indeed, if $x$ and $y$ are twice the proposed and current values of one machine register, then $|x-y|\le2$, and
\[
                 \max(x+8g,y+4)-4-4g
\]
selects $x$ for $g=1$ and $y$ for $g=0$. The two arguments differ by at least two in absolute value. Whenever a tie is possible, including at $T=0$, implement the positive part by the strict formula of Section~\ref{sec:registers}.

With $c$ counters and $s$ states, including the sink and the unreachable state, the unit and the three clock registers $B,T,\rho$ bring the register count to $c+s+4$. Two signs and two time levels give projective dimension $4(c+s+4)$, independent of the input and the choice of stopping state.

Compile the doubled updates in pairs as in Lemma~\ref{lem:simheight} and use the resulting rows in \eqref{eq:feedback}. For each choice of $q$ let $D$ be the corresponding row-sum bound. Put $C=D+3$ and initialize each pair for a signed register $z$ at $(C+z_+,C+(-z)_+)$. Observe the two components of the state indicator of $r$. At time $i$ their order difference is $2^i\mathbf1_{\{\mathrm{state}=r\}}$. Before reaching $q$ the resets of Lemma~\ref{lem:wait} advance the machine one instruction at a time. Thus the difference is always nonnegative and is positive somewhere exactly on $H$. In particular, if $S_\pm(x)=\sum_{i\ge0}u_{\pm,i}x^{i+1}$, then
\[
 S_+(x)-S_-(x)=x\sum_{i\ge0}\mathbf1_{\{\mathrm{state}_i=r\}}(2x)^i .
\]
Strict monotonicity in \eqref{eq:renewalroot} gives the two comparison assertions. Proposition~\ref{prop:renewalroot} gives the height assertions.

\tagline{A stopped clock}
Entry into $q=r$ occurs at a reset, with $B=-1$ and $T\ge4$. The added unit cancels the decrement of $T$ from then on. Thus $B$ keeps doubling, $T$ stays fixed, $g=0$ and no further instruction runs. All maximizing choices stabilize. For either observation, $S(z)=\sum_{i\ge0}u_i z^{i+1}$ has a tail given by powers of one integral matrix $L$. Multiplying $1-S(z)$ by $\det(I-zL)$ gives an integer polynomial with constant term one. It vanishes at $1/\lambda$ since $\lambda>D$ and the row sums of $L$ are at most $D$. Its reciprocal polynomial is monic, proving integrality.

\tagline{A continuing clock}
Otherwise the clock runs forever, even after a visit to $r$ in the second family. On each interval $[a,b)$ of Lemma~\ref{lem:wait} the machine is stationary, $B<T$, $T\ge0$ and $g=0$. Thus even the strict comparisons implementing $(-T)_+$ have the same outcome at $T=0$ as at $T>0$. The register $\rho$ is overwritten at every step and enters no test. The maximizing matrix is constant on this interval. Its continuation lies coordinatewise below the true trajectory. The two trajectories cannot agree forever. Indeed the difference of the pair for $\rho$ would then satisfy a fixed linear recurrence by Cayley--Hamilton, whereas it has arbitrarily long zero runs followed by a nonzero term. Once a discrepancy occurs, positivity of every matrix entry propagates it to every coordinate.

Replace the tail starting at $a$ by its linear continuation. At $z=1/\lambda$ the resulting error in $S$ is strictly positive and $O((Dz)^b)$. Clearing the matrix denominator gives a nonzero value of an integer polynomial of degree $O(a+1)$ and logarithmic height $O(a+1)$. For algebraic $z$ the fixed-field norm bound of Section~\ref{sec:norm} contradicts $b/a\to\infty$. Thus both degrees are transcendental.

In the second family a visit to $r$ lasts only until the next reset. The two true order sequences therefore agree eventually. For large $a$ the two linear continuations also agree from $a$ onward, since they agree for at least the matrix size and satisfy the same characteristic recurrence. Write $S_{\pm,a}$ for the continued series of Section~\ref{sec:norm}. The common remainder $R_a=S_+-S_{+,a}=S_--S_{-,a}$ is nonzero, has nonnegative coefficients and vanishes through degree $b$.

Let $z_\pm=1/\lambda_\pm$ and let $S_{\pm,a}(\alpha_{\pm,a})=1$ at the positive crossings. The initial state differs from $r$, so $u_{\pm,0}=C>D$. Both the true and continued crossings lie in $(0,1/C]$. Writing $\mathbf c$ for the initial order vector, we bound the coefficients of $x^{i+1}$ in each true and continued series by $\|\mathbf c\|_\infty D^i$. On $[0,1/C]$ this gives
\[
 C\le S'_{\pm,a}(x)\le\frac{\|\mathbf c\|_\infty}{(1-D/C)^2},
 \qquad \alpha_{\pm,a}-z_\pm\asymp R_a(z_\pm)
\]
by the mean value theorem, with constants independent of $a$. Clearing $\det(I-xM)$ in $1-S_{\pm,a}(x)$ gives integer polynomials with constant term one, degree and logarithmic coefficient height $O(a+1)$, since $M$ ranges over a finite list and $\|v_a\|_\infty\le\|\mathbf c\|_\infty D^a$.

On $H$ we have $z_+<z_-$ and
\[
  0<\frac{R_a(z_+)}{R_a(z_-)}
      \le (z_+/z_-)^b,\qquad R_a(z_-)\ll (Dz_-)^b .
\]
Lemma~\ref{lem:wait} gives $b/(a+1)^3\to\infty$, the stronger estimate needed for two roots. The \crit{} proves algebraic independence of $z_+,z_-$ and hence of their reciprocals. Off $H$ equality gives dependence.

\tagline{Input equations}
The equivalences give completeness on the parameter. Encode each formula by a tree of sums, products, reciprocals and powers. Only one exponent and one coordinate of the point vary, so these codes are primitive recursive in~$n$. A partial program deciding any listed test on every promised input would decide $H$. Even a recognizer for equality, required to halt precisely on equal pairs among promised inputs, would enumerate the complement of $H$ by running it on all generated inputs in parallel. The same argument applies to transcendence in the first family and dependence in the second.
\end{proof}

\Needspace{10\baselineskip}\subsection{Proofs of Theorems~\ref{thm:renewal} and~\ref{thm:pair}}\label{sec:deductions}
\begin{proof}[Proof of Theorem~\ref{thm:renewal}]
Use the first family of Theorem~\ref{thm:decisionexact}. Halting gives two strictly ordered algebraic integers. Nontermination gives one transcendental value. Each test would decide halting, since the equations and the points in Proposition~\ref{prop:renewalroot} are computable from the input.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Compile the input into a program run on zero. In the second family of Theorem~\ref{thm:decisionexact} the clock runs forever. Both roots are transcendental, equal on nontermination and algebraically independent on termination. Proposition~\ref{prop:renewalroot} gives the arithmetic realizations.
\end{proof}
\subsection{Hardness with equations in both directions}
\begin{corollary}[Explicit equations and inverses]\label{cor:generalcomparison}
In the dimension of Theorem~\ref{thm:decisionexact}, over $\Q$ or $\mathbb F_p$, even when both maps and their inverses are supplied as rational expression trees, strict comparison of first dynamical degrees is c.e.-hard and equality is co-c.e.-hard under computable injections.
\end{corollary}
\begin{proof}
Use the pair of forward codes from Theorem~\ref{thm:decisionexact} together with the inverse substitutions for \eqref{eq:feedback}. All codes are valid on the image. The input $n$ is recovered by reading the distinguished exponent $C+n$ in the forward expression. The reduction is therefore injective. The two predicates on its image are respectively membership and nonmembership in $H$.
\end{proof}
\begin{deduction}[Comparison on valid codes]
In the dimension and over the fields of Corollary~\ref{cor:generalcomparison}, strict comparison of first dynamical degrees on valid codes with inverses is c.e.-complete and equality is co-c.e.-complete.
\end{deduction}
\begin{proof}
Validity is decidable. Evaluate each expression tree in the rational function field in independent variables, checking at every reciprocal that its argument is defined and nonzero. Perform both compositions with the same checks and test the two identity maps by clearing denominators. All coefficient operations are effective over $\Q$ and over each $\mathbb F_p$.

Clear denominators and homogenize the forward maps. Xie~\cite[Remark~1.3]{X} gives computability of the mixed degrees for these presentations. By~\cite[Theorem~1.4]{X} we can therefore enclose each first dynamical degree in intervals of length $2^{-\ell}$ for successive $\ell$. A strict comparison holds exactly when some pair of intervals is strictly separated in the specified direction. This gives a c.e.\ test. The union of the two strict directions recognizes inequality. Together with invalid codes it gives the complement of equality on valid codes. Corollary~\ref{cor:generalcomparison} supplies both lower bounds.
\end{proof}

The classifications for algebraicity and algebraic independence in Theorem~\ref{thm:decisionexact} concern its two parameter families.

\Needspace{13\baselineskip}\subsection{Lists in a common dimension}\label{sec:lists}
\begin{corollary}[Lists of arbitrary length]\label{cor:lists}
In a fixed projective dimension independent of the list length, for every $s\ge1$ the construction gives $s+1$ transcendental first dynamical degrees. They are all equal on nontermination and jointly algebraically independent on termination.
\end{corollary}
\begin{proof}
We keep the denominator $1+X_\nu$ and add just one auxiliary pair, independently of the list length. To see this, first add $s+1$ pairs with both entries initially $C$, increasing $C$ to dominate the new degree bound. If $A_i$ is the sum of all current orders, assign to pair $j$ at the next step the two orders
\[
       A_i+j u_{+,i}+(s-j)u_{-,i},\qquad
       A_i+(s-j)u_{+,i}+j u_{-,i}.
\]
These orders come from monomials multiplied by the common product. Each new pair has the same sum $2A_i+s(u_{+,i}+u_{-,i})$, independently of $j$. For the $j$th map retain only that pair among the added pairs. In the polynomial part of every current row replace the omitted factors in the common product by the $s$th power of the product of the two retained variables. Indeed if the common sum at time $i$ is $p_i$, the omitted pairs contribute $sp_i$ to $A_i$. By induction the retained orders and the original registers therefore agree with those in the larger system. Take $C$ above the degree bounds for both descriptions. The original registers see the same common addition on both sides, so their differences are unchanged. The new positive observations are identical off $H$. On $H$ they increase strictly with $j$ at a visit to $r$, shifted by one step, and eventually coincide again. On sufficiently late intervals their linear continuations agree too, by the common characteristic recurrence. The continuation errors thus coincide, and the \crit{} gives joint independence. Thus for every fixed $s\ge1$ joint independence is c.e.-complete and dependence is co-c.e.-complete on the parameter, in a fixed projective dimension independent of $s$.
\end{proof}

\startsection{Undecidable arithmetic degrees on a fixed map}\label{sec:fixedarithmetic}
Theorem~\ref{thm:arithmetic} showed how to obtain algebraically independent arithmetic degrees by varying the point. We now use a fixed map to encode the decision problems of Theorem~\ref{thm:renewal}. Here the map and its dimension differ from those in Theorem~\ref{thm:arithmetic}.

\begin{theorem}[A single map with undecidable arithmetic degrees]\label{thm:fixedarithmetic}
There is a birational map $f$ of projective space over $\mathbb Q$ and a computable sequence $(P_i)$ of rational points with everywhere defined forward orbits and existing arithmetic degrees for which each of the following problems is undecidable.
\begin{enumerate}
\item Given $i,j$, decide whether $\alpha_f(P_i)=\alpha_f(P_j)$, or whether $\alpha_f(P_i)>\alpha_f(P_j)$.
\item Given $i$, decide whether $\alpha_f(P_i)$ is algebraic.
\end{enumerate}
Each $P_i$ lies on an invariant fiber, and $\alpha_f(P_i)$ equals the first dynamical degree of the induced map on that fiber. In particular the dynamical-degree decisions of Theorem~\ref{thm:renewal} over $\mathbb Q$ remain undecidable for a family in which only the coefficients vary and both the maps and their inverses have uniformly bounded projective degrees.
\end{theorem}

Fix the first machine of Theorem~\ref{thm:decisionexact}. In this section we load program $n$ by a coefficient $q=n+2$, keeping all exponents fixed. A second coefficient $\eta\in\{0,1\}$ chooses which member of the output pair is observed. On the total space both coefficients are coordinates fixed by the map. The marked orbits lie in the corresponding invariant fibers.

\begin{proof}
\tagline{Testing a residue at a new pole}
Use the undoubled registers of Section~\ref{sec:fixedclock}. At a pole of multiplicity $e$, the two orders of a pair representing $z$ differ by $ez$. Let $X_0=X_{1,-}$ denote the minus coordinate of the unit register. Add a current coordinate $W$ and its delay $Z$. With $w$ denoting minus the valuation and $w(0)=-\infty$, the loading flag $s$ uses the test
\[
                  e I=\max\{0,2(w(W)-w(X_0))+2es-e\}.
\]
The ratio $W/X_0$ will always be integral at the pole. While $s=1$, the ratio is either a unit, giving $I=1$, or zero modulo the $e$th power of the maximal ideal, giving $I=0$. When $s=0$, the first term wins strictly. To implement the test, the two monomials
\[
   D_0=X_0^2 X_{s,-}^2 X_{1,+},\qquad
   D_1=W^2 X_{s,+}^2 X_{1,-}
\]
have order difference $w(D_1)-w(D_0)=2(w(W)-w(X_0))+2es-e$. Thus replacing $D_0$ by $D_0+D_1$ adds $e I$ to the order.

\tagline{Fixed equations}
The update in Section~\ref{sec:fixedclock} specifies precisely which rows receive this addition. Each row $G_i$ contains $X_0\prod_j X_j$ and a factor $D_0$ or $D_0+D_1$. In particular, $G_0/X_0$ is polynomial and each $G_i$ is positive for real $X_j>0$ and arbitrary real $W$. Let $D\ge2$ bound the polynomial degrees in the active variables and the effective order row sums for both choices in the test. Use the signed initialization with $C=D+3$, taking $s=h=k=1$ for a newly created pole and $s=h=k=0$ for an initial pole. These give two fixed vectors $c,c^*$ respectively. The other registers start with the input zero and the clock at $(-1,4)$. For the output coordinates $X_-,X_+$ put
\[
 A=1+(1-\eta)X_-+\eta X_+,\qquad H_i=A^{-c_i}.
\]
Define the map by
\begin{align*}
 X_i'&=G_i+Y_i+H_i, &Y_i'&=X_i,\\
 W'&=(W+X_0)G_0/X_0+Z-qH_0, & Z'&=W.
\end{align*}
Adjoin $q'=q$ and $\eta'=\eta$. Recovering the old current variables from the delays and solving for the old delays by subtraction proves birationality both generically on the total space and on the fibers used here. The finite list of fixed exponents gives a common bound on the projective degrees in both directions after clearing denominators and homogenizing.

\tagline{Exact initialization}
Suppose a zero of $A$ of order $e$ occurs where all variables are regular, including the parameters. Write $\mathfrak m$ for the maximal ideal of the valuation ring. At the next step the paired orders are $ec_i$ and $W'/X'_0\equiv-q\pmod{\mathfrak m^e}$. Indeed $W'+qX'_0$ is regular and $X'_0$ has pole order $ec_0$. In the following local calculation $n$ denotes age, with $n=0$ at this new state. At every later update,
\[
 \frac{W'}{X'_0}-(W/X_0+1)=
 \frac{Z-(W/X_0+1)Y_0-(q+W/X_0+1)H_0}{X'_0}.
\]
We prove simultaneously that the paired orders follow the prescribed simulation and that
\begin{equation}\label{eq:loadcounter}
                 W(n)/X_0(n)\equiv n-q\pmod{\mathfrak m^e}.
\end{equation}
Assume the residue characteristic is zero or greater than $q$. At ages $0\le n<q$ the integer $n-q$ is a unit. Thus $I=1$ and the loading flag remains one for these $q$ steps. At age $q$ the ratio vanishes modulo $\mathfrak m^e$ and the test gives zero. The rule $s'=I$ then turns the flag off permanently. As detailed in Section~\ref{sec:fixedclock}, two initial delays cancel the first two increments. The clock starts running with the required input $q-2$.

For the induction, at birth the paired pole orders are at least $e$ and all delays have order at most the current maximum $M$. If \eqref{eq:loadcounter} holds at the current age, the test has the prescribed strict outcome. The common product ensures every new paired order is at least $M+e$. In the winning term $W$ can occur only if $w(W)=w(X_0)$. The inverse powers vanish because $A$ has a pole. The numerator in the quotient identity above has pole order at most $M$ and $w(X'_0)\ge M+e$, proving the next congruence and preserving the bound on delays. When $s=0$ from the outset this argument preserves integrality in every residue characteristic.

Let $v_n(q)$ be the paired order vector of the new pole for multiplicity one. Homogeneity of the winning rows gives $e v_n(q)$ for multiplicity $e$. These orders are independent of $\eta$ since only the vanishing terms involve the observation. The two row bounds give $\|v_n(q)\|_\infty\le D^n\|c\|_\infty$.

\tagline{The finitely many small primes}
For $m_q=q!$ start the rational orbit at
\[
                X_i=m_q^{-c_i^*},\qquad W=Z=Y_i=0 .
\]
Every prime $p\le q$ is an initial pole of multiplicity $v_p(m_q)$. At these primes $W/X_0$ starts integral and $s=0$. Their common order vector $v_n^*$, before scaling by the multiplicity, follows the clock on input zero. The denominator $A$ always has a pole there. All newly created poles therefore have residue characteristic greater than $q$. Away from poles, the coordinates remain regular until $A$ vanishes since $G_0/X_0$ is polynomial. Over the reals the paired coordinates stay positive and $0<H_i\le1$, so the orbit is defined and the real logarithmic sizes are $O_q(D^n)$.

Write $u_n(q)$ and $u_n^*$ for the selected entries of the two order vectors. The zero masses of $A$ now satisfy
\[
 B_n=(\log m_q)u_n^*+\sum_{j<n}B_j u_{n-j-1}(q)+\log A(n).
\]
Indeed $\sum_{p\le q}v_p(m_q)\log p=\log m_q$. The initial and real contributions have size $O_q(D^n)$ and are positive. Formula~\eqref{eq:initialpoles} gives $B_n\asymp_q\lambda^n$ with
\[
                 1=\sum_{n\ge0}u_n(q)\lambda^{-n-1},\qquad \lambda>D .
\]
For the full height, $W,Z$ do not increase the maximal pole orders. With $V_n(q)=\|v_n(q)\|_\infty$ and $V_n^*=\|v_n^*\|_\infty$, the finite part is
\[
       (\log m_q)V_n^*+\sum_{j<n}B_j V_{n-j-1}(q).
\]
In particular the last term $B_{n-1}V_0(q)$ already gives a lower bound of order $\lambda^n$. The upper bound follows by summing a geometric series with ratio $D/\lambda<1$. The real part is $O_q(D^n)$, and adjoining the frozen rational parameters changes the height by $O_q(1)$. Thus $\alpha_f(P)=\lambda$.

\tagline{The degree on a fiber}
Use independent variables for all current and delayed coordinates, including $W,Z$. With $Z$ as the shear variable replace $X_i$ by $X_i+Z^{c_i^*}$ and $W$ by $W+Z^2$ at the initial time only. The ratio $W/X_0$ is integral at infinity since $c_0^*>2$. This gives the initial evolution with $s=h=k=0$. Every new pole has residue characteristic zero. Hence the same two counts hold with $\log m_q$ replaced by $1$ and with no real terms. The shear and its inverse have bounded degree, so the degree comparison in Proposition~\ref{prop:renewalroot} identifies the same rate on that fiber.

Section~\ref{sec:fixedclock} completes the argument for the stopped and continuing cases. During loading the output difference is zero. After loading it is the indicator of $r$. On termination the rates are distinct algebraic integers. On nontermination they are equal and transcendental. The argument uses the fixed-field norm estimate of Section~\ref{sec:norm} with the finite prefix included. Indexing the inputs by $2n+\eta$, with $q=n+2$, gives an effective sequence, so any of the proposed algorithms would decide halting.
\end{proof}
\Needspace{12\baselineskip}\subsection{The stopped clock on a single map}\label{sec:fixedclock}
The first clock of Theorem~\ref{thm:decisionexact} completes the proof of Theorem~\ref{thm:fixedarithmetic}. For either observation the arithmetic degree is an algebraic integer on $H$ and transcendental off $H$. The corresponding fiber degrees have the same dichotomy.

Use $r$ as the stopping state and $q=n+2$ as the coefficient in Section~\ref{sec:fixedarithmetic}. Reserve $W$ for the extra coordinate of that section, writing $V$ for the positive part called $W$ in the clock. Work with undoubled registers. For proposed and current machine values $x,y$, the selector is now $\max(x+4g,y+2)-2-2g$, strict since $|x-y|\le1$. Denote the selected next value of the input counter $J$ by $\widetilde J$. Start the machine outside $r$ with $J=0$, $B=-1$, $T=4$ and $\rho=0$. Add three bits $s,h,k$. With the test $I$ of Section~\ref{sec:fixedarithmetic}, use
\[
\begin{aligned}
 J'&=\widetilde J-k+I, & B'&=2B+V+I,\\
 T'&=T-1-3(-T)_++4V+\mathbf1_{\{\mathrm{state}=r\}}+I,
   & (s',h',k')&=(I,0,h).
\end{aligned}
\]
Keep the other updates unchanged, in particular $\rho'=g$.

To specify the polynomial rows, compile these assignments with $I=0$ into pairs $P_i$. Put
\[
 D_0=X_0^2X_{s,-}^2 X_{1,+},\qquad D_1=W^2X_{s,+}^2 X_{1,-}.
\]
Use $G_i=X_0(\prod_j X_j)P_i D_0$, replacing the final factor by $D_0+D_1$ in the plus entries for $J,B,T,s$. This adds exactly $I$ to the four decoded differences. Take $C=D+3$ with $D$ bounding all polynomial degrees and both effective row sums. Use the signed initialization above, in particular $(C,C+1)$ for $B$.

At a new pole start with $s=h=k=1$. By \eqref{eq:loadcounter}, $I=1$ for exactly the first $q$ steps. During these steps $V=g=0$ and the added units keep the clock at $(-1,4)$. The bit $k$ cancels the first two increments of $J$, leaving $J=n$ at age $q$. At that age $I=0$ and the next step clears $s$ permanently. The undoubled clock therefore runs from age $q$ onward. The common monomial factors add the same order to each member of a pair, so the output difference is exactly the indicator of $r$.

At the initial primes dividing $q!$, and at infinity for the degree calculation, start with $s=h=k=0$. For the degree calculation we may also shear $W\mapsto W+Z^2$, using $Z$ as the shear variable. The initial order of $X_0$ is at least three, so $W/X_0$ is still integral. These places follow the clock on input zero. Only their growth bound and the positivity of their observed orders enter \eqref{eq:initialpoles}. The new-pole streams have a finite common prefix, followed by the stopped-clock construction. The fixed monomial factors preserve positivity of the branch matrices. The arguments for a stopped and a continuing clock therefore apply, with the finite prefix included when clearing the matrix denominator. This gives the stated dichotomy and the same comparison test as in Theorem~\ref{thm:fixedarithmetic}.

Index the two points by $i=2n+b$, with $b=\eta\in\{0,1\}$. The assignments of the points and of the forward and inverse fiber equations are primitive recursive. For each fixed $b$, the parameter $n$ can be recovered from the $q$-coordinate of the point and from the literal $q$ in the equation for $W'$. Reconstructing the code tests membership in the corresponding range. On these ranges algebraicity and integrality are c.e.-complete and transcendence is co-c.e.-complete, both for the points and for the fibers. On the emitted pairs with the same $n$, strict comparison in the direction $\lambda_+>\lambda_-$ is c.e.-complete and equality is co-c.e.-complete. In each case the lower bound follows from the injective parametrization and the upper bound from recovery of $n$ and the halting test.

\Needspace{11\baselineskip}\subsection{An independent sequence on one map}\label{sec:indfixed}
\begin{corollary}\label{cor:indfixed}
A single birational self-map of $\mathbb P^{44}$ over $\Q$ has a sequence of rational points with strictly increasing, algebraically independent arithmetic degrees. The same numbers are first dynamical degrees of specializations of a one-parameter family of bounded degree on $\mathbb P^{42}$. They converge exponentially to a transcendental first dynamical degree.
\end{corollary}
\begin{proof}
Use the same clock with a flag of variable duration. Take two states and one counter, initially zero. Both instructions jump to the initial state, so the other state $r$ is unreachable. Start $h=k=0$ and apply the factor $D_0+D_1$ only to the plus entry of $s$. Thus only $s'=I$ receives the increment. At a new pole $s$ stays one through age $q$, then becomes zero. The clock runs from age zero for every $q$. Observe $X_{s,+}$ for both choices of $\eta$, so $A=1+X_{s,+}$. The second parameter $\eta$ is redundant and we take $\eta=0$ on the marked fibers. Retaining it as a coordinate gives ten pairs of current coordinates, their delays, $W,Z$ and the two frozen parameters. Thus the fixed map acts on $\mathbb P^{44}$ and its fiber maps on $\mathbb P^{42}$.

For $q<q'$ the order vectors agree through age $q$. The larger parameter gives one extra unit in the plus entry of $s$ at age $q+1$, per unit multiplicity. Subsequent updates preserve coordinatewise order, since on the longer run each remaining increment adds a unit to the same entry of the common update. The common product spreads the strict inequality to every coordinate at age $q+2$. Thus the roots $z_q=1/\lambda_q$ decrease strictly, and the degrees increase strictly.

For a finite list of parameters, take clock intervals starting after all flags have cleared. The decoded registers agree and every selected matrix is common to the list. At the start of each such interval, the difference between two order vectors is an equal shift within each pair. Products add the shifts and a swap of two equal shifts changes nothing. In the pair formula a maximum with input shifts $h_1,h_2$ adds $h_1+h_2$ on both sides. The shift therefore propagates identically under the actual update and its linear continuation. Here the clocks are synchronized in absolute time, so the remainders agree without any power of the series variable. They are nonzero by the pulse argument above. The \crit{} proves independence. Formula~\eqref{eq:initialpoles} identifies the point and fiber degrees.

\tagline{A transcendental accumulation point}
For the limiting map omit $W,Z,q,\eta$ and retain the paired coordinates and their delays. In the plus row for $s$ replace $D_0+D_1$ by the single monomial
\[
                 D_1^{\mathrm{eff}}=X_0^2 X_{s,+}^2 X_{1,-} .
\]
Keep $D_0$ in every other row. At a new pole start with $s=1$, as before. In units of the pole multiplicity the order of $D_1^{\mathrm{eff}}$ exceeds that of $D_0$ by $2s-1=1$, so $s$ stays one forever. All other decoded updates agree with those of the continuing clock. The resulting map has the form of \eqref{eq:feedback} with observation $X_{s,+}$. Proposition~\ref{prop:renewalroot} identifies its first dynamical degree with the reciprocal of the limiting crossing, and the continuing clock argument of Section~\ref{sec:norm} proves transcendence.

Write $S_\infty$ for this series. Its orders agree with those for $q$ through age $q$. Both sequences are bounded by $\|c\|_\infty D^i$ at age $i$, so on $[0,1/C]$
\[
  |S_q(x)-S_\infty(x)|
  \le \frac{2\|c\|_\infty}{C(1-D/C)}(D/C)^{q+1}.
\]
Both crossings lie in this interval, and both derivatives are at least $C$. Thus the crossings converge exponentially by the mean value theorem. The limiting crossing is positive, so the same holds for their reciprocals.
\end{proof}

\startsection{Leading heights of polynomial automorphisms}\label{sec:leadheight}
In Theorem~\ref{thm:renewal} a computation controls the exponential growth rate. We next prescribe the rate and ask how much of the computation the leading coefficient can retain.

For a dominant polynomial self-map $f$ of affine space over $\mathbb Q$, let $h(x)=h([1:x_1:\cdots:x_N])$ denote the absolute logarithmic Weil height. Write $\delta(f)=\lambda_1(f)$ and define the forward height by
\[
                   \widehat h_f(x)=\lim_{n\to\infty}\delta(f)^{-n}h(f^n(x))
\]
when the limit exists. The arithmetic degree at $x$ is the limit of $\max\{1,h(f^n(x))\}^{1/n}$ when it exists. If $\delta(f)>1$ and the displayed limit is positive and finite, the arithmetic degree exists and equals $\delta(f)$.

\begin{theorem}[A fixed polynomial automorphism]\label{thm:leading}
There are a polynomial automorphism $f$ of affine space over $\mathbb Q$, with both $f$ and its inverse over $\mathbb Z[1/2]$, and a fixed coordinate permutation $\sigma$ of order two with these properties.
\begin{enumerate}
\item $\delta(f)=d$ is an integer greater than one, $\deg f^n\asymp d^n$, and $\widehat h_f$ exists at every algebraic point.
\item There is no algorithm deciding, given $x\in\mathbb Z[1/2]^N$, whether $\widehat h_f(x)=\widehat h_f(\sigma x)$. This holds even on an explicitly parametrized family where both heights are strictly positive and both arithmetic degrees are $d$.
\item On another explicitly parametrized family, deciding whether $(\widehat h_f(x)-\widehat h_f(\sigma x))/\log 2$ is rational is impossible. On this family it is either rational or a Liouville number.
\end{enumerate}
\end{theorem}

For the rational extension of $f$ to projective space, Silverman's canonical height~\cite[p.~4]{Silverman} uses the limsup of $n^{-\ell_f}\delta(f)^{-n}h(f^n(x))$. Here $\deg f^n\asymp d^n$ gives $\ell_f=0$. Part~1 shows that the limsup is a limit at every algebraic affine point.

We use the simulation of Lemma~\ref{lem:simheight}. Two additional pairs of coordinates accumulate the difference of pole orders in the leading heights of two points.
\subsection{Passing to the leading height}
\begin{proof}[Proof of Theorem~\ref{thm:leading}]
Use two machines. The first executes one instruction per step. The second executes an instruction at each reset of the clock in Section~\ref{sec:classification}, stopping the clock upon entry into $r$. Choose a common even integer $d>\max(4,D)$, where $D$ bounds all the row degrees $\deg G_i$ in both machines. In each machine let $X_+,X_-$ be the pair for the state indicator of $r$. Append
\[
       L'=L^dX_+ + L_0/2,\quad L_0'=L,\qquad
       R'=R^dX_- + R_0/2,\quad R_0'=R.
\]
Write $A,B$ for the two resulting automorphisms. After recovering the old machine coordinates, one inverts the appended pairs by subtraction and multiplication by two. Take a third block of the same size as $B$ with identity action. Define
\[
 f(x,y,z)=(A(x),B(y),z),\qquad
 \sigma(x,y,z)=(\tau x,z,y),
\]
where $\tau$ interchanges the two appended pairs. This is an involutive permutation of coordinates.

The machine coordinates after $n$ steps have degrees at most $D^n$. Hence the largest coordinate degree $e_n$ of the product satisfies $e_{n+1}\le d e_n+D^n$, with $e_0=1$. In either active block the current $L$ has degree $d^n$ in its initial value alone, since the machine action is invertible and the delayed term has lower degree. Thus $d^n\le e_n\le2d^n$ and $\delta(f)=d$.

Group the machine coordinates and the identity block into $z_n$, and the appended coordinates into $y_n$. For any algebraic point use the number field generated by its coordinates, which is unchanged by the automorphism and its inverse. We claim
\[
     h(z_n)=O(D^n),\qquad
     h(y_{n+1})\le d h(y_n)+h(z_n)+O(1).
\]
At each place $v$ write $\|y\|_v=\max(1,\max_i|y_i|_v)$, and similarly for $z$. The updates give
\[
 \|z_{n+1}\|_v\le C_v\|z_n\|_v^D,\qquad
 \|y_{n+1}\|_v\le C_v\|y_n\|_v^d\|z_n\|_v,
\]
with $C_v=1$ away from infinity and the places above two. Summing the logarithms with the usual local weights and iterating the first bound gives the claimed estimates. In particular the positive increments of $d^{-n}h(y_n)$ are $O((D/d)^n)$, hence summable. Nonnegativity bounds the sum of the negative increments in magnitude by the initial value plus the sum of the positive increments. Thus the sequence converges. Since $0\le h(z_n,y_n)-h(y_n)\le h(z_n)$, the full normalized height has the same limit.
\tagline{Reading a pole order}
Activate just one block, taking all other coordinates zero. In this block initialize the machine as in Lemma~\ref{lem:simheight}. Put $L=2^{-C}$ for a sufficiently large fixed $C$, and $L_0=R=R_0=0$. Write $v_{i,n}$ for the current machine pole orders. They are bounded by $D^n\max_i c_i$, since the order of a polynomial row is at most its total degree times the largest input order. The active order satisfies
\[
            l_0=C,\qquad l_{n+1}=d l_n+v_{+,n}.
\]
Indeed the orders increase strictly and the delayed term has smaller order. All real coordinates stay at most one in absolute value, and the only possible finite pole is at two. The full logarithmic height is $\max(l_n,\max_i v_{i,n})\log 2$. Thus
\begin{equation}\label{eq:haltheight}
      \frac{\widehat h_f(x)}{\log 2}=C+\sum_{n\ge0}d^{-n-1}v_{+,n}.
\end{equation}
Starting in the right pair replaces $v_{+,n}$ with $v_{-,n}$.

\tagline{Two input families}
In the first block let the input counter hold the program code. For each register use initial orders $C+z_j(0),C$ with $C$ sufficiently large. Subtracting the two instances of \eqref{eq:haltheight} gives
\[
       \frac{\widehat h_f(x)-\widehat h_f(\sigma x)}{\log 2}=d^{-1}\sum_{n\ge0}(2/d)^n\mathbf 1_{\{\mathrm{state}_n=r\}} .
\]
It vanishes precisely on nontermination. Both heights are positive, so the two arithmetic degrees equal $d$.

For the second family activate only the middle block, using the signed initial orders of Section~\ref{sec:classification} with a common additional shift so that the real bound holds. The shift preserves every register difference and every comparison. Under $\sigma$ this initial point moves into the identity block and has zero leading height. The quotient in part~3 therefore equals $\widehat h_f(x)/\log 2$ for the stopped clock.

We use two features of that clock, proved in Section~\ref{sec:classification} directly from the update rule and Lemma~\ref{lem:wait}. On termination the vector of orders eventually follows one integral matrix, so $\widehat h_f(x)/\log 2$ is rational by \eqref{eq:haltheight}. Otherwise there are intervals $[a,b)$ with $a\to\infty$ and $b/a\to\infty$ on which one matrix $M$ governs the orders. Continuing $M$ beyond the interval gives a lower bound which becomes strict in every coordinate. Indeed every row of the true update is a maximum including the chosen row, and a discrepancy propagates to every row by positivity. Equality forever would make the reset indicator multiplied by $2^n$ linearly recurrent, contrary to arbitrarily long zero runs followed by new pulses.

The continued sum has denominator dividing $K d^a$ for a fixed positive integer $K$. Its tail is obtained by applying $(I-M/d)^{-1}$ to the order vector at time $a$ and multiplying by $d^{-a-1}$. The row sums are at most $D<d$ and only finitely many matrices occur. Its error is strictly positive and $O((D/d)^b)$. Since $b/a\to\infty$, the reduced denominators are unbounded and the errors are smaller than every fixed inverse power of the denominators along a subsequence. Thus $\widehat h_f(x)/\log 2$ is a Liouville number. Both input families consist of effectively specified dyadic points, which completes the reductions.
\end{proof}

\startsection{Degree sequences and differential transcendence}\label{sec:degreecode}
Write $e_n(f)=\deg f^n$ for total degree in the standard affine coordinates, $e_0(f)=1$, and
\[
                    E_f(z)=\sum_{n\ge0}e_n(f)z^n .
\]
Degrees are those of coordinate polynomials over the ground field. In particular no identities of functions on a finite set of rational points are imposed over a finite field. The integers $e_n(f)$ are used as coefficients over $\mathbb C$ in every characteristic. The series $E_f$ is differentially algebraic if some nonzero polynomial over $\mathbb C(z)$ in the series and finitely many derivatives vanishes, and differentially transcendental otherwise. We call a series D-finite if it satisfies a nonzero homogeneous linear differential equation over $\mathbb C(z)$. A tame polynomial automorphism is a composition of affine automorphisms and elementary polynomial shears.

\begin{theorem}[Undecidable degree growth tests]\label{thm:degreecode}
One can choose a single tame polynomial automorphism $F$ over $\mathbb Z$, an integer $d>1$ and an effective family of polynomial shears $C$ over $\mathbb Z$ with the following properties over every field. We specify a shear by the exponents of the monomials added to its coordinates. For $f=C^{-1}FC$ the first dynamical degree is $d$, the full degree sequence is independent of the field, and
\[
                     c(f)=\lim_{n\to\infty}d^{-n}e_n(f)
\]
exists in $(0,\infty)$. Nevertheless the following problems on this family are undecidable.
\begin{enumerate}
\item Determine whether $E_f$ is rational. The input can be promised to have either a rational or a differentially transcendental series. Deciding differential algebraicity, D-finiteness or the existence of an eventual linear recurrence with constant rational coefficients or with coefficients in $\mathbb C[n]$ is also impossible.
\item Determine whether $c(f)$ is rational, or whether it is algebraic.
\item Given two members, determine whether their leading coefficients $c(f)$ are equal.
\end{enumerate}
In particular one can obtain a differentially transcendental degree series for a tame automorphism with integer dynamical degree.
\end{theorem}

The conjugacies preserve the first dynamical degree. They allow the rest of the degree sequence, including its leading coefficient, to record a computation. For background on degree growth and on the dynamical degrees of affine-triangular automorphisms see Urech~\cite{U} and Blanc and van Santen~\cite{BvS}. Nguyen~\cite[Theorem~A and Remarks~1.1, 5.3]{N} proves non-holonomicity under spectral hypotheses for monomial maps and asks about differential transcendence in the toric setting. The examples here concern a different class of maps.

\subsection{Long agreement with rational series}
The following criterion is a consequence of Kolchin's approximation theorem in characteristic zero~\cite{Kolchin}. Indeed, substitute $z=1/t$ in a rational approximation $T=P/Q$ and multiply numerator and denominator by $t^k$. The resulting polynomials have degree at most $k$. If $S$ is irrational and differentially algebraic, so is $S(1/t)$ over $\mathbb C(t)$, since $d/dz=-t^2\,d/dt$. Kolchin's bound at infinity gives $\operatorname{ord}_0(S-T)=O_S(k+1)$. For rational $S$ the same estimate follows by cross-multiplication. We give a direct proof using Euler derivatives.

\begin{lemma}\label{lem:degreegap}
Suppose $S\in\mathbb C[[z]]$ has rational approximations $T\ne S$ regular at zero, of numerator and denominator degrees at most $k$, for which $\operatorname{ord}_0(S-T)/(k+1)$ is unbounded. Then $S$ is differentially transcendental.
\end{lemma}
\begin{proof}
Put $\theta=z\,d/dz$. Passing from ordinary derivatives to Euler derivatives is an invertible triangular change over $\mathbb C(z)$. If there is a differential relation, clear its denominators and choose a nonzero
$P\in\mathbb C[z,X_0,\ldots,X_m]$ of least total degree in the $X_i$ such that $P(S,\theta S,\ldots,\theta^m S)=0$. Write $P(S)$ for this evaluation. Minimality and characteristic zero imply
\[
       e=\min_i\operatorname{ord}_0 P_{X_i}(S)<\infty .
\]
Take approximations with $N=\operatorname{ord}_0(S-T)$ and $N/(k+1)\to\infty$. Euler differentiation preserves the lower bound on order. Thus $P(T)$ vanishes to order at least $N$. Its numerator degree is $O_P(k+1)$ by the quotient rule, with denominator a unit at zero, so $P(T)=0$ for all sufficiently late approximations.
For $N>e$ the terms of order at least two in the Taylor expansion in the differences have order greater than $N+e$. The coefficient of $z^{N+e}$ in $P(S)-P(T)$ is therefore
\[
          [z^N](S-T)\cdot\sum_{i=0}^m [z^e]P_{X_i}(S)\,N^i .
\]
The polynomial in $N$ is nonzero by the choice of $e$. It cannot vanish at unbounded integers $N$.
\end{proof}

\subsection{Two blocks for the degree series}\label{sec:gapblocks}
Use two copies of the clock with stopping state $q=r$ from Section~\ref{sec:classification}. In \eqref{eq:machinehenon} replace $Y_i/2$ by $Y_i$. Observe the positive component $X_\nu$ of the pair for $r$ in the first copy and the negative component in the second. Give each block its own fixed variable $t$ and append
\[
             (L,L_0)\longmapsto(L^dX_\nu+L_0,L),
\]
where the integer $d$ exceeds a common row degree bound $D$. The product $F$ is tame over $\Z$. In each block first add $L^dX_\nu$ to $L_0$ and interchange the pair. Then add $G_i(X)$ to each $Y_i$ and exchange the current and delayed blocks.

In each block the shear $C$ adds $t^{c_i}$ to $X_i$ and $t^h$ to $L$, with $h=1+\max_i c_i$. Use a fixed initialization in one block and encode the input in the other, called the selected block. In both blocks take the exponents from Section~\ref{sec:classification}. In the selected block increase every $c_i$ by twice the largest fixed $c_i$ before choosing $h$. This preserves the register differences and all comparisons. We may select either block for a given input.

\begin{readoutlemma}
Let $h$ be the selected exponent of $L$, let $u_j$ be the observed order at step $j$ in that block and put $U(z)=\sum_{j\ge0}u_jz^j$. Over every field the degrees of $f=C^{-1}FC$ satisfy
\begin{equation}\label{eq:degreadout}
       (1-dz)(E_f(z)-1)=z\bigl(dh+U(z)\bigr),\qquad
       c(f)=h+d^{-1}U(1/d).
\end{equation}
\end{readoutlemma}
\begin{proof}
Compute degrees in $F^nC$ before applying $C^{-1}$. In either block the current machine degrees start at $c_i>1$, with the delayed degrees all one. As in Lemma~\ref{lem:simheight}, the common product in $G_i$ makes every new current degree exceed the old maximum and the delayed degree. The comparisons in the sums are strict, so these degrees follow the order vector in every characteristic. Their maximum $m_n$ satisfies $m_{n+1}\le Dm_n$.

In each block the degree of $L$ starts above $m_0$ and grows by at least a factor $d$, so it stays above $m_n$ and the delayed degree. In the selected block it therefore satisfies
\[
             \ell_0=h,\qquad \ell_{n+1}=d\ell_n+u_n .
\]
Write $\bar\ell_n,\bar m_n$ for the corresponding degrees in the other block. Initially $\ell_0-\bar\ell_0\ge\bar m_0$ by the shift. If $\ell_n-\bar\ell_n\ge\bar m_n$, then
\[
 \ell_{n+1}-\bar\ell_{n+1}\ge d(\ell_n-\bar\ell_n)-\bar m_n
              \ge (d-1)\bar m_n\ge\bar m_{n+1}.
\]
For $n\ge1$ the final subtractions in $C^{-1}$ have smaller degree than $\ell_n$. Thus $e_n(f)=\ell_n$ for $n\ge1$, whereas $e_0(f)=1$. Summing the recurrence gives the first identity in \eqref{eq:degreadout}. Dividing by $d^{n+1}$ and summing gives the second, since $u_n=O(D^n)$ and $D<d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:degreecode}]
By \eqref{eq:degreadout}, $c(f)$ is finite and positive, so $\lambda_1(f)=d$. On termination the order vector eventually follows one integral matrix. Hence $U(z)$ and $E_f(z)$ belong to $\Q(z)$, and $c(f)$ is rational.

On nontermination take the intervals $[a,b)$ of Section~\ref{sec:norm}, with $a\to\infty$ and $b/a\to\infty$. Continue the maximizing matrix $M$ from time $a$ to obtain
\[
 U_a(z)=\sum_{j<a}u_jz^j+z^a e_\nu^{\mathsf T}(I-zM)^{-1}v_a .
\]
The reset pulses and positivity of $M$ give a nonzero difference $U-U_a$ with nonnegative coefficients, vanishing through degree $b$. Substituting $U_a$ for $U$ in \eqref{eq:degreadout} gives a rational approximation to $E_f$ with numerator and denominator degrees $O(a+1)$, since the matrix size is fixed. Its error $z(U-U_a)/(1-dz)$ is nonzero and vanishes through degree $b+1$. Lemma~\ref{lem:degreegap} proves differential transcendence.

As in Section~\ref{sec:leadheight}, $h+d^{-1}U_a(1/d)$ has denominator at most $\exp(O(a+1))$ and falls short of $c(f)$ by a strictly positive $O((D/d)^b)$. Thus $c(f)$ is Liouville. For the two choices of selected block the exponent $h$ is the same and $u_{+,j}-u_{-,j}=2^j\mathbf1_{\{\mathrm{state}_j=r\}}$. The two values of $c(f)$ therefore agree exactly on nontermination.

A rational series here has an eventual constant-coefficient recurrence over $\Q$, by clearing the matrix denominator. Conversely, any eventual recurrence $\sum_{i=0}^s p_i(n)e_{n+i}=0$ with $p_i\in\mathbb C[n]$ not all zero makes
\[
        \sum_{i=0}^s z^{s-i}p_i(\theta-i)E_f(z)
\]
a polynomial. The operator is nonzero, as is seen by applying it to $z^m$ for large $m$ and comparing the distinct powers. Differentiating sufficiently often gives a nonzero homogeneous linear differential equation. Thus each proposed test distinguishes the two cases.
\end{proof}

\subsection{A simultaneous dichotomy for a single degree sequence}

For a birational map $F$ in this subsection we use $E_F(z)=\sum_{n\ge0}(\deg F^n)z^n$ with \emph{projective} degrees, regarded as a series over $\mathbb C$ regardless of the ground field.

\Needspace{9\baselineskip}\begin{corollary}\label{cor:renewalseries}
In fixed dimension one can effectively associate to each program and input a birational map of projective space with the following alternatives over every field.
\begin{enumerate}
\item On termination the degree series is rational and the first dynamical degree is an algebraic integer.
\item On nontermination the degree series is differentially transcendental and the first dynamical degree is transcendental.
\end{enumerate}
The full degree sequence is independent of the field.
\end{corollary}

\begin{proof}
Use the first clock in Theorem~\ref{thm:decisionexact}. To make the observed coordinate maximal at every pole, take the pair for the register $j$ fixed at one. Let $D_0$ be the original degree bound and multiply both rows of this pair by
\[
                   (X_{j,+}X_{j,-})^{D_0}.
\]
Write $D$ for the new degree bound. Start with the old vector $c^0$, add $D$ to every entry and add $\max_i c_i^0$ once more to both entries of pair $j$. Denote this new vector by $c$ and set $\nu=(j,+)$.

These changes preserve all register differences and strict comparisons. In particular $v_{j,+}-v_{j,-}=2^n$ at age $n$. The entry $v_\nu$ is maximal at age zero. Whenever it is maximal, each unchanged row gives at most $D_0 v_\nu$, whereas the added factor alone contributes $D_0(v_{j,+}+v_{j,-})$ to the observed row. Thus $v_\nu$ remains maximal. All matrix entries stay positive, and $\min_i c_i>D+2$.

Let $f$ be the resulting map \eqref{eq:feedback} using $\nu$ for the denominator. With $\psi(x,y,t)=((x_i+t^{c_i})_i,y,t)$ put
\[
                      F=\psi^{-1}\circ(f\times{\rm id})\circ\psi .
\]
For $n\ge1$ the last subtraction in $F^n$ does not affect any poles. Here $t$ is an additional independent variable. At the initial hyperplane the current orders after the first update already exceed all $c_i$, and elsewhere $t$ is regular. At every pole the maximum order belongs to $X_\nu$, and equals the pole order of $1+X_\nu$ before the final subtraction. Its total over all divisors is $B_n$. The same pole count as in Proposition~\ref{prop:renewalroot} now gives
\[
       \deg F^n=B_n\quad(n\ge1),\qquad
       E_F(z)=1-u_0+\frac{U(z)}{1-zU(z)}.
\]
The correction $1-u_0$ accounts for the identity iterate. The order recurrence is independent of the field, so the entire degree sequence is as well. The extra factor preserves the register differences and the linear intervals. On termination the tail is generated by a fixed integral matrix. Thus $U$ and $E_F$ are rational, and clearing the matrix denominator in $1-zU(z)$ gives an integer polynomial of constant term one vanishing at $1/\lambda_1(F)$. The reciprocal polynomial proves integrality.

On nontermination the linear continuation argument of Section~\ref{sec:norm} proves transcendence of $\lambda_1(F)$. Replace the tail of $U$ by its linear continuation from $a$, giving a rational series $U_a$ of numerator and denominator degrees $O(a+1)$. It agrees with $U$ through degree $b$ and differs eventually. The rational series
\[
             1-u_0+\frac{U_a}{1-zU_a}
\]
has the same degree bound up to a fixed additive constant. It differs from $E_F$ by $(U_a-U)/((1-zU_a)(1-zU))$, so the order of contact is unchanged. Lemma~\ref{lem:degreegap} gives differential transcendence.
\end{proof}

\subsection{A single normalized value}
\begin{corollary}\label{cor:onecall}
For effective families of inputs, each of the quantities $\widehat h_f(x)/\log 2$ in Theorem~\ref{thm:leading} and $c(f)$ in Theorem~\ref{thm:degreecode} is rational on termination and Liouville on nontermination. In the second family the degree series is rational on termination and differentially transcendental on nontermination.
\end{corollary}
\begin{proof}
In the second test of Theorem~\ref{thm:leading} the permuted point has leading height zero. Hence the difference divided by $\log 2$ equals $\widehat h_f(x)/\log 2$. For Theorem~\ref{thm:degreecode} fix either choice of selected block. The same orders govern its degree series and its leading coefficient, as shown in Section~\ref{sec:gapblocks}.
\end{proof}
\startsection{Higher dynamical degrees of polynomial maps}\label{sec:polyhigher}

A birational polynomial map is a polynomial self-map of affine space with a rational inverse. We use two concrete graph sections. In dimension seven we count five source cuts and two target cuts on the split model described below. For the penultimate index in dimension $N$, we cut the source by a hyperplane and the target by a line. In each case we take the sum of local lengths after extension to an algebraic closure of the coefficient field, then take the limit of the $n$th roots for the $n$th iterate. We write $\lambda_2^{\rm split}$ and $\lambda_{N-1}^{\rm line}$ to specify these conventions.

\Needspace{13\baselineskip}\begin{theorem}[Polynomial maps at higher indices]\label{thm:polyhigher}\leavevmode
\begin{enumerate}
\item There is a sequence of birational polynomial self-maps of $\mathbb A^7$ with integral coefficients whose values of $\lambda_2^{\rm split}$ are algebraically independent over $\Q$. The same formulas give the same values over every field.
\item In a fixed dimension $N$, equality, strict comparison, algebraicity and integrality over $\Z$ of $\lambda_{N-1}^{\rm line}$ are undecidable on a family of birational polynomial maps over $\Q$ with uniformly bounded degrees in both directions. In another fixed dimension a single family works over every prime field, with no degree bound required. The input consists of the polynomial equations alone. In either family one can append any fixed number of identity coordinates and use the penultimate index in the resulting dimension.
\end{enumerate}
\end{theorem}

\tagline{A consequence of the plane example}
A transcendental higher degree for a polynomial map already follows from Bell, Diller and Jonsson~\cite{BDJ}. Over $\mathbb C$ take a homogeneous polynomial lift $F\colon\mathbb A^3\to\mathbb A^3$ of their plane map $f$ of degree $d$. Projection to $\mathbb P^2$ gives a rational model on $\mathbb P^2\times\mathbb P^1$ with radial coordinate $r\mapsto h(u)r^d$, where $h$ is generically nonzero. The generic fiber degree at time $n$ is $d^n$. The product formula and log-concavity~\cite[Theorem~1.1]{Tr} give
\[
 \lambda_2(F)=\max\{\lambda_2(f),d\lambda_1(f)\}=d\lambda_1(f),
\]
since $\lambda_2(f)\le\lambda_1(f)^2$ and $\lambda_1(f)\le d$. The lift below uses two radial variables with an exponent matrix of determinant one. It preserves birationality and transfers an entire independent sequence.

\subsection{Homogeneous lifts}
\begin{proof}[Proof of Theorem~\ref{thm:polyhigher}, part~1]
Let $f$ be the five-coordinate map of Theorem~\ref{thm:five} with $C=63+i$, $i\ge0$. Write $u=(X_0,X_Z,X_T,X_d,L)$, put $h(u)=(1+X_0)^{C+100}$ and set $d=C+160$. The entries of $(h,hf)$ are polynomials of degree at most $d$. Homogenize this tuple to degree $d$ in six variables to obtain $H$. Define
\[
 F(x,t)=\big(t^{d-1}H(x),t x_0\big),\qquad x=r(1,u).
\]
In these coordinates the base map is $f$ and the two remaining coordinates satisfy
\[
 (r',t')=\big(h(u)r^d t^{d-1},rt\big),\qquad
 B=\begin{pmatrix}d&d-1\\1&1\end{pmatrix}.
\]
After recovering $u$ by $f^{-1}$ we obtain $r=r'/(h(u)(t')^{d-1})$ and $t=t'/r$. These identities hold at the generic point in every characteristic.

Let $\rho$ be the larger root of $T^2-(d+1)T+1$. The direct calculation in Appendix~\ref{sec:directlift} gives
\begin{equation}\label{eq:polyformula}
            \lambda_2^{\rm split}(F)=\rho\,\lambda_1(f).
\end{equation}
For each index $i$ the factor $\rho$ is a nonzero algebraic number independent of the ground field. Multiplying each member of an algebraically independent sequence by its own nonzero algebraic factor preserves independence over $\Q$. Theorem~\ref{thm:five} now gives both assertions.
\end{proof}

\begin{deduction}[Ordinary second dynamical degrees]\phantomsection\label{sec:ordinarysecond}
Over every ground field the ordinary second dynamical degrees on $\mathbb P^7$ of the maps in Theorem~\ref{thm:polyhigher}\textup{(1)} are algebraically independent over $\Q$.
\end{deduction}
\begin{proof}
Work over an algebraic closure. On $X=\mathbb P^5\times\mathbb P^1\times\mathbb P^1$ with coordinates $(u,r,t)$ on the common chart, write $L=A+R+T$ for the Segre hyperplane class, the sum of the three factor hyperplane classes. Let $\Gamma_n$ be the closed graph of the iterate in $X\times X$. The count in Appendix~\ref{sec:directlift} is
\[
 D_n=\deg\bigl([\Gamma_n]\cdot L_s^5 L_t^2\bigr).
\]
Expanding the powers gives exactly the ordered assignments of five source and two target rows. For each assignment the complement of the smooth open graph over the common chart has dimension at most six. Each row still imposes one independent condition on its own coefficients at any fixed point. The incidence argument of Section~\ref{sec:graphchart} therefore applies, with the same interpretation of multiplicities as local lengths.

The change $x=r(1,u)$ identifies the two models birationally. By invariance of dynamical degrees under birational conjugacy~\cite[Theorem~1.1(1)--(2)]{Tr}, the limiting rate of $D_n$ is the ordinary $\lambda_2(F)$ on $\mathbb P^7$, even though the finite counts can differ. Now apply \eqref{eq:polyformula}.
\end{proof}

\subsection{Uniform reductions and the penultimate degree}
\begin{proof}[Proof of Theorem~\ref{thm:polyhigher}, part~2]
We construct rational maps whose inverses are polynomial. The final step computes the penultimate section length of each polynomial iterate from the first degree of its rational inverse.

\tagline{A polynomial inverse}
To make the penultimate degree record the computation, modify \eqref{eq:feedback}. With $m$ current coordinates, $A(X)=1+X_\nu$ and $H_i=A(X)^{-c_i}$, put
\[
 \begin{aligned}
 h(X,Y)&=\big((G_i(X)+Y_i H_i)_i,X\big),\\
 P(X,Y)&=\big(Y,\big((X_i-G_i(Y))A(Y)^{c_i}\big)_i\big).
 \end{aligned}
\]
Then $P=h^{-1}$ is polynomial, and $h$ maps the open set $A(X)\ne0$ isomorphically onto $A(Y)\ne0$. We first show that $\lambda_1(h)$ is the rate $\lambda$ of Proposition~\ref{prop:renewalroot}, whose reciprocal solves $1-zU(z)=0$.

Use the independent variables and the shear from that proposition, taking one of the delayed coordinates as shear parameter. At infinity and at any old pole, each $H_i$ vanishes, so $Y_iH_i$ has smaller pole order than the leading term of $G_i$. Consider an irreducible polynomial $p$ where $A$ vanishes while all current and delayed coordinates are regular. We claim that every $Y_i$ is a unit there.

Write $M=2m$ for the number of independent variables. Choose a variable in which $p$ has positive degree. The other $M-1$ variables have algebraically independent residues, since no nonzero polynomial in them is divisible by $p$. The polynomial inverse, iterated back to the start and followed by the inverse shear, recovers all $M$ initial variables polynomially from the current tuple. This identity holds in the function field, so it can be reduced at $p$ whenever the current tuple is regular. If $Y_i$ also vanished, the two fixed residues $X_\nu=-1$ and $Y_i=0$ would leave only $M-2$ generators for a field containing $M-1$ algebraically independent elements. This proves the claim.

Thus at a zero of order $e$ the terms $Y_iH_i$ have pole orders $ec_i$, while every $G_i$ is regular. The next state has the full vector $ec$. These are all possible sources of poles. The resulting pole recurrence, maximum-order calculation and removal of the shear are unchanged, proving the claim. This argument concerns the generic point only and requires no assertion that the $Y_i$ are units along a specified rational orbit.

\tagline{Bounded degrees over the rationals}
On the individual fibers of Theorem~\ref{thm:fixedarithmetic}, keep $A,H_i,G_i$ and define $h$ by
\[
 \begin{aligned}
 X'_i&=G_i(X,W)+Y_i H_i, & Y'_i&=X_i,\\
 W'&=(W+X_0)G_0(X,W)/X_0+Z-qY_0 H_0, & Z'&=W .
 \end{aligned}
\]
Its inverse $P$ first sets $X=Y'$, $W=Z'$. It then recovers
\[
 \begin{aligned}
 Y_i&=(X'_i-G_i(X,W))A(X)^{c_i},\\
 Z&=W'-(W+X_0)G_0(X,W)/X_0+q(X'_0-G_0(X,W)).
 \end{aligned}
\]
The quotient $G_0/X_0$ is polynomial, so this inverse is polynomial and the same open-set isomorphism holds. The degrees in both directions are uniformly bounded since only $q$ and the choice of the observed coordinate vary.

Use the shear with the initial exponents $c^*$ as in Theorem~\ref{thm:fixedarithmetic}. The same residue argument with $M=2m+2$, now including $W,Z$, gives the input orders $ec$ at every new pole. There $W'+qX'_0$ is regular before division by $X'_0$, giving the initial congruence. At each subsequent update
\[
 \frac{W'}{X'_0}-\left(\frac W{X_0}+1\right)
       =\frac{Z-(q+W/X_0+1)Y_0H_0}{X'_0}.
\]
Assuming integrality of $W/X_0$ and the prescribed tests, the numerator has pole order at most the current maximum paired order. The common product in $G_0$ makes the denominator's pole order larger by at least $e$. The error therefore belongs to $\mathfrak m^e$. The residue field here has characteristic zero, so the congruence at the current step forces the prescribed test before the next update, as in Theorem~\ref{thm:fixedarithmetic}. This proves \eqref{eq:loadcounter} by induction. At infinity the same bound preserves integrality with $s=0$. In the notation of that theorem the zero masses in the function field consequently satisfy
\[
       B_n=u_n^*+\sum_{j<n}B_j u_{n-j-1}(q).
\]
The initial term has growth $O(D^n)$, and the denominator of the generating series is unchanged. Thus $\lambda_1(h)$ equals the first degree on the corresponding fiber of Theorem~\ref{thm:fixedarithmetic}.

\tagline{The image of a general hyperplane}
We give the degree calculation directly from the polynomial equations. Let $Y=P^n(X)$ in dimension $M$ for either family, and write its rational inverse in primitive affine form $X_i=R_i(Y)/Q(Y)$. Give the source hyperplane independent coefficients $U_0,\ldots,U_M$. Its incidence image has ideal equal to the kernel of the substitution
\[
        Y\longmapsto P^n(X),\qquad
        U_0\longmapsto-\sum_{i=1}^M U_iX_i,
\]
which fixes the other $U_i$. This kernel is generated by
\[
                    Q(Y)U_0+\sum_{i=1}^M R_i(Y)U_i .
\]
Indeed the displayed polynomial vanishes under substitution. Conversely, substitute $X_i=R_i(Y)/Q(Y)$ in any resulting identity. Division in $U_0$ over the field of rational functions in $Y$ gives divisibility by the displayed linear form. Primitivity gives divisibility over the polynomial ring by Gauss's lemma.

\Needspace{10\baselineskip}
\tagline{The generic line section}
To compute the local lengths, take a line $Y=a+bs$ with all entries of $a,b$ algebraically independent over the field of the $U_i$. Impose
\[
 U_0+\sum_i U_iX_i=0,\qquad P^n(X)=a+bs .
\]
The incidence equation on this line is a polynomial in $s$ of degree $\max\{\deg Q,\max_i\deg R_i\}$. The independent $U_i$ prevent cancellation of the highest terms and the independent direction $b$ preserves their degree. Its quotient algebra recovers the full section algebra. Indeed $Q(a+bs)$ is a unit modulo the incidence equation. The incidence form is primitive and linear in the $U_i$, so it is coprime to $Q(Y)$. After adjoining $b,s$ the substitution $Y\mapsto a+bs$ is an isomorphism of polynomial rings with inverse $a\mapsto Y-bs$. Coprimality persists after passing to the fraction field in $U,a,b$. The inverse formulas now give $X_i=R_i(a+bs)/Q(a+bs)$ in the quotient. The two substitutions are inverse to one another, so the dimension of the section algebra is the stated degree. After scalar extension this dimension is the sum of the local lengths, including any nonreduced contributions.

Finally $\deg Q<\max_i\deg R_i$. Otherwise all inverse coordinates would be regular at the generic point of the hyperplane at infinity. Substituting them into the polynomial tuple $P^n$ would make every $Y_i$ regular there. Appending identity coordinates $Z_j$ adds numerators $Z_jQ$ without increasing the maximum degree or introducing a common factor. Thus in every padded dimension $N$ the length at time $n$ is exactly $\deg(P^{-n})$, and
\[
        \lambda_{N-1}^{\rm line}(P\times{\rm id})=\lambda_1(P^{-1}).
\]
The reductions of Theorems~\ref{thm:renewal} and~\ref{thm:fixedarithmetic} therefore apply. Use the halting test with the algebraic output described in Section~\ref{sec:classification}. In both constructions a halting program yields algebraic integers and a nonhalting program yields a common transcendental value. The two observations give a strict inequality precisely in the halting case. The formulas for $P$ produce the polynomial equations by primitive recursion, so the tests require no code for the inverse.
\end{proof}

\begin{deduction}[The weak Perron conjecture for polynomial maps]\phantomsection\label{sec:perron}
A birational polynomial self-map of $\mathbb C^N$ defined over $\Q$ can have transcendental penultimate dynamical degree on $\mathbb P^N$. In particular the conjecture for all indices in Bisi, Hauenstein and Truong~\cite[Conjecture~1.2]{BHT} is false.
\end{deduction}
\begin{proof}
Choose a program that loops forever in the rational construction of Theorem~\ref{thm:polyhigher}\textup{(2)} and extend scalars to $\mathbb C$. The line $Y=a+bs$ is general since these parameters describe a dense open set of projective lines. Its section computes the ordinary graph degree by Section~\ref{sec:graphchart}. Equivalently, transposing the graph gives
\[
 D_{N-1}(P^n)=D_1(P^{-n})=\deg(P^{-n}).
\]
Thus $\lambda_{N-1}(P)=\lambda_{N-1}^{\rm line}(P)=\lambda_1(P^{-1})$ is transcendental. A weak Perron number is an algebraic integer.
\end{proof}

Compare also Dang and Favre~\cite[Conjectures~1 and~2]{DF}. The argument concerns higher degrees of polynomial maps with rational inverses. It does not settle the first-degree question or the separate question for polynomial automorphisms.

\Needspace{10\baselineskip}
\subsection{Decision problems at every fixed index}\label{sec:alldecisions}
\begin{deduction}[Exact decisions for higher dynamical degrees]
For any fixed $k\ge1$, the dynamical-degree conclusions of Theorems~\ref{thm:renewal} and~\ref{thm:pair} hold with $\lambda_k$ in place of $\lambda_1$, in dimensions depending on $k$. This includes the promise of two transcendental values. In Theorem~\ref{thm:renewal} over $\Q$ one can require uniform bounds on the degrees of both the maps and their inverses.
\end{deduction}
\begin{proof}
Replace each output map $f$ in dimension $N$ by $k$ identical blocks in dimension $kN$. The argument in Section~\ref{sec:powers} gives
\[
                   \lambda_k(f^{\times k})=\lambda_1(f)^k.
\]
Taking a positive integral power preserves equality and strict order on positive numbers. A number is algebraic if and only if its $k$th power is algebraic, and the same holds for integrality over $\Z$ by transitivity. A nonzero polynomial in two variables remains nonzero after substituting $X^k,Y^k$, so independence is preserved as well.

Writing down the blocks is effective over each of the stated fields. For the bounded family take the fiber maps of Theorem~\ref{thm:fixedarithmetic}. Multiplication of the $k$ denominators bounds the degree of each product in terms of $k$ and the original bound, in both directions. This argument concerns dynamical degrees only.
\end{proof}
\appendix
\Needspace{14\baselineskip}
\section{Computing the degree of the seven-dimensional lift}\label{sec:directlift}
\begingroup\small
We prove \eqref{eq:polyformula} for the lift in Theorem~\ref{thm:polyhigher}. One source and target assignment gives the lower estimate. For the upper estimate we control the degree of every system of seven equations, changing the last two generators when both radial outputs occur.

\subsection*{The section count}
Fix a member of the family and a ground field $k$. Write $\lambda=\lambda_1(f)$ for the first degree of the base map and $\rho$ for the larger eigenvalue of
\[
 B=\begin{pmatrix}d&d-1\\1&1\end{pmatrix}.
\]
We have $1\le\lambda\le d<\rho$. In the coordinates $x=(r,ru_1,\ldots,ru_5)$ the polynomial lift sends
\[
 (u,r,t)\longmapsto(f(u),h(u)r^d t^{d-1},rt).
\]
Write $(u_n,r_n,t_n)$ for the resulting iterate at the generic point. Use the three factors of $\mathbb P^5\times\mathbb P^1\times\mathbb P^1$ on each side of the graph. On the affine chart the six blocks of coordinates are $(u,r,t,u_n,r_n,t_n)$. The graph ideal consists of their polynomial relations over $k$.

Assign each of five source rows and two target rows to a factor on its own side. Each row imposes an affine linear equation, including a constant term, on that factor. For each assignment we take all row coefficients algebraically independent over $k$. They may vary with the assignment and the iterate. A line factor can be represented in five coordinates by padding with four zeros. After extending to an algebraic closure of the coefficient field, sum the local lengths of the quotient by the graph ideal and the seven equations. The sum over all $3^7$ assignments is $D_n$.

Two rows on the same line factor have no common zero. Permuting rows on either side preserves length. With $A,R,T$ denoting the base and the two line factors, the surviving choices and their multiplicities are encoded by
\[
 20 A^3 RT+5 A^4 T+5 A^4 R+A^5,\qquad
 A^2+2 AR+2 AT+2 RT .
\]
For instance there are $5\cdot4$ choices of distinct source positions for $R,T$. Write $M_{ab}(n)$ for the length of a representative of source type $a$ and target type $b$, numbering the terms in the displayed order from zero. Thus $D_n$ is a weighted sum of sixteen lengths.

\subsection*{Replacing a section by a field degree}
Let $K$ be the rational function field in the row coefficients. Evaluate the seven affine forms on the assigned blocks to obtain $w_1,\ldots,w_7$. The section count is
\[
 M_{ab}(n)=[K(u_1,\ldots,u_5,r,t):K(w_1,\ldots,w_7)],
\]
where an infinite extension contributes zero. To see this, first impose the rows at independent levels. Translating each constant coefficient by its level is an invertible change of parameters. The coordinate algebra of the six blocks has fraction field $K(u_1,\ldots,u_5,r,t)$ since it contains all seven source coordinates. If the rows are algebraically independent, localizing at the nonzero polynomials in the rows produces an algebraic domain over $K(w_1,\ldots,w_7)$. It is a field and equals the full fraction field. The extension is finite because it is finitely generated. For dependent rows a polynomial relation evaluated at independent levels is a nonzero scalar in the ideal, so the generic section is empty. In either case the finite algebra has the same dimension after extension to an algebraic closure, where that dimension equals the sum of its local lengths.

\subsection*{Lower estimate from a single entry}
Take $a=b=1$. The four source base rows and one target base row give an extension $A_0\subset B_0$ of degree $d_n=\deg(f^n)$ by the first-degree comparison. The fifth source row adjoins $t$ to both fields. The remaining target row is an invertible affine change of $r_n=\gamma r^{e_n}$, where $e_n=(B^n)_{11}>0$ in one-based indices and $\gamma\in B_0(t)^\times$.

For any finite extension $F\subset E$, any transcendental $z$ over $E$ and $\gamma\in E^\times$, one has
\[
 [E(z):F(\gamma z^e)]=e[E:F]\qquad (e>0).
\]
If $b_i$ is a basis of $E$ over $F$, use $b_i z^j$ for $0\le j<e$. Clearing denominators and separating powers modulo $e$ proves independence. The span is stable under multiplication, and finite-dimensionality supplies inverses for its nonzero elements. This proves the formula including the inseparable case. Apply it first with $z=t,\ e=1,\ \gamma=1$, then with $z=r,\ e=e_n$. Thus
\[
  M_{11}(n)=e_n d_n.
\]
The sum of the four entries of $B^n$ lies between $\rho^n$ and $4e_n$. This one term has weight ten in $D_n$, so its contribution alone gives the desired lower exponential growth.

\subsection*{Upper estimate for every entry}

Fix $\lambda<L<\rho$. Choose $C_0\ge1$ so that $d_j\le C_0L^j$ for all $j$. Let $\delta(g)$ denote the maximum of the degrees of a reduced numerator and denominator in the seven split variables. It is subadditive under multiplication and unchanged by inversion of a nonzero function. Each entry is bounded by
\[
 7^7\prod_{j=1}^7\max(1,\delta(w_j)).
\]
Here is one way to obtain this coarse bound. In the finite case the rows are algebraically independent by transcendence degree. For $d_j'=\max(1,\delta(w_j))$, put $D=\prod d_j'$ and $a_j=D/d_j'$. Passing to the powers $w_j^{a_j}$ multiplies the extension degree by $\prod a_j$, as is seen by separating monomials into residue classes. These powers have a common denominator and numerators of degree at most $7D$. Multiply a field basis over the new row field by all monomials of total degree at most $q$ in the new rows, then clear denominators. The resulting independent polynomials have degree at most $7Dq+O(1)$. Comparing their number with the dimension of that polynomial space as $q$ tends to infinity bounds the new degree by $(7D)^7$. Dividing by $\prod a_j$ proves the estimate.

Call $\max(1,\delta(w))$ the cost of a row $w$. In split coordinates every source row has cost one. A target base form costs $O(L^n)$. The coefficient $h(u_j)$ has degree at most $C'L^j$ for a fixed $C'\ge1$, since $h$ is a power of an affine linear form. Each radial output costs $O((n+1)\rho^n)$ by the exponent recursion. This suffices for the three target types with at least one base equation.

\subsection*{The two radial outputs}
When both radial outputs occur, remove their invertible affine changes, then replace them by the pair of monomials with exponent matrix $B^{-m}$. The generated field is unchanged because $\det B=1$. The initial variables contribute exponents from $B^{n-m}$, and the coefficient $h(u_j)$ contributes exponents from $B^{n-m-1-j}$. The absolute entry sum of a negative power is the entry sum of the corresponding positive power by the adjugate formula. Using the bound $3\rho^\ell$ for the entry sum of $B^\ell$ for $\ell\ge0$, the total degree of the transformed pair is bounded by
\[
  3C'(n+1)\max\{\rho^{n-m},\rho^mL^n\}.
\]
Choose the least $m\in\{0,\ldots,n\}$ with $\rho^{n-m}\le \rho^m L^n$. The square of the maximum is at most $\rho^2(\rho L)^n$. Consequently all entries are $O((n+1)^2(\rho L)^n)$. The weights sum to 217. Taking $n$th roots, then letting $L$ decrease to $\lambda$, proves
\[
  \lim_{n\to\infty} D_n^{1/n}=\rho\lambda.
\]
This proves the claimed formula for the split section count.
\par\endgroup

\Needspace{16\baselineskip}
\section{Generic sections and products}\label{sec:graphfiltration}
\begingroup\small
Here we give the finite-iterate argument used in the formalization to pass between graph equations, local lengths and differences of ranks. It works in every characteristic.

\subsection*{The two degree bounds}
Let $k$ be a field. Consider a graph chart with two finite coordinate blocks $x,y$ in a field of transcendence degree $r$ over $k$. We may pad either block with zeros. Put $A=k[x,y]$ and let $W(m,n)$ be the $k$-span of products $p(x)q(y)$ with $\deg p\le m$, $\deg q\le n$. Write $H(m,n)=\dim_k W(m,n)$ and let $\Delta_m,\Delta_n$ be unit forward differences. Give each row its own algebraically independent coefficients, including the constant term. For $0\le j\le r$ impose $j$ target rows followed by $r-j$ source rows. Write $D_j$ for the sum of the local lengths of this joint section after passing to an algebraically closed extension of the coefficient field. Then
\[
                    \Delta_m^{r-j}\Delta_n^j H(m,n)=D_j
\]
for all sufficiently large $n$ and then all sufficiently large $m$, with the latter threshold allowed to depend on $n$.

At each step take the previous row coefficients into the ground field, and use the quotient algebra by those rows in place of $A$. It need not be reduced. Extension to the full coefficient field preserves the ranks of the two filtrations and commutes with the quotients. A fresh affine row $g$ is regular. Indeed its constant coefficient is transcendental over the field generated by all other coefficients of the row. In a vector space basis of the old algebra, a nonzero tensor killed by $g$ would have a finite nonzero span of coefficients over that field stable under the constant coefficient. The characteristic polynomial on this span gives a contradiction.

\subsection*{Recovering the degree bound on division}
For a source row it remains to show
\[
            ga\in W(m+1,n)\quad\Longrightarrow\quad a\in W(m,n)
\]
in large bidegrees, and similarly in the target block. Before adding the new coefficients, form the subalgebra
\[
 R=\bigoplus_{m,n\ge0} W(m,n)S^m T^n\subset A[S,T].
\]
It is generated by $S,Sx_i$ and $T,Ty_i$. In $R/(ST)$ a pure term of bidegree $(m+1,n+1)$ vanishes precisely when its coefficient belongs to $W(m,n)$. This follows by comparing coefficients and persists after extending scalars.

Extend now to the new coefficient field. Let $I$ be generated by $S,Sx_i$ in this quotient. On localizing at any one generator, the marked equation $Sg$ divided by that generator is an affine generic row with an independent constant coefficient. Thus every element killed by $Sg$ is annihilated by some power of each generator. It lies in the $I$-power torsion submodule $M$. The ring is Noetherian, so $I^b M=0$ for some $b$. By Artin--Rees~\cite[Lemma~10.51.2]{Stacks}, there is a $c$ such that $M\cap I^N=I^{N-c}(M\cap I^c)$ for $N\ge c$. The right side vanishes for $N\ge b+c$. Hence $Sg$ acts injectively on $I^N$.

\subsection*{From division to lengths}
First assume $a\in W(m+1,n+1)$ and $ga\in W(m+1,n)$. The class of $a S^{m+1}T^{n+1}$ is killed by $Sg$, since the coefficient of its product with $Sg$ already occurs one step earlier in both degrees. The class belongs to $I^{m+1}$, so for large $m$ it vanishes. This is the desired drop to $W(m,n)$. Every element belongs to some $W(m+d,n+d)$. Apply the same step successively from that level down to $W(m,n)$. The argument for a target row interchanges the two blocks.

In particular, for a source row the kernel on $W(m+1,n)$ of the map to the next quotient is exactly $g W(m,n)$. Regularity gives the rank difference $H(m+1,n)-H(m,n)$, now with $H$ denoting the rank before this cut. The analogous statement holds in the target direction. Each quotient carries the filtration on the images of the two blocks. The final algebra is finite over the coefficient field by the generic-section argument. Its filtration stabilizes to the full algebra because the two blocks generate it. Successive differences therefore give its dimension, which is the sum of local lengths after the stated extension. This proves the formula, including any nonreduced contributions.

\subsection*{Independent factors}
Take two rational maps in disjoint variables of dimensions $r,s$. Use the Segre coordinates on both the source and target of their product. The bidegree rank is the product of the two ranks. Indeed, on each side the products of at most $m$ Segre coordinates span all pairs of monomials of degree at most $m$ in each factor, by padding with the constant slots. The same holds for $n$ on the other side. The map from the tensor product of the two function fields to the joint function field is injective, as is seen by clearing the two sets of denominators separately.

Write $D_j,E_j$ for the graph multidegrees of the factors. The graph count at index $t$ of this product is
\[
  \sum_{\substack{0\le j\le r\\0\le t-j\le s}}
       \binom{r+s-t}{r-j}\binom{t}{j}D_j E_{t-j},
       \qquad 0\le t\le r+s .
\]
Indeed, for $\Delta h(m)=h(m+1)-h(m)$, induction gives
\[
 \Delta^d(uv)(m)=\sum_{i=0}^d\binom di\,\Delta^i u(m)\,\Delta^{d-i}v(m+i).
\]
Apply this rule in both degree variables. A difference of total order exceeding the dimension of a factor vanishes eventually, by taking further differences of the constant formula above. The only surviving terms assign exactly $r$ differences to the first factor and $s$ to the second. The shifts in the product rule leave the eventual constants unchanged.

\Needspace{10\baselineskip}
\subsection*{From Segre coordinates to ordinary projective coordinates}
\phantomsection\label{sec:comparecounts}
Here is the comparison used in Theorem~\ref{thm:all}. Let $m$ be the dimension of the product and let $D_t$ and $S_t$ be the ordinary and Segre counts at the same iterate. We claim
\[
                   D_t\le S_t\le 2^m D_t .
\]
On each side the ordinary coordinate list is contained in the linear span of the Segre coordinates and $1$. Conversely every Segre coordinate has degree at most two in the ordinary coordinates. The two lists generate the same algebra. Padding a list by constants or repeating entries leaves the sampled ranks unchanged, so the mixed difference formula gives the same counts.

First fix the target list and impose the $t$ target equations. In the resulting quotient, fix a sufficiently large target filtration degree. Replacing the ordinary source list by the Segre list enlarges the source filtration at level $p$, and the new space lies in the old one at level $2p$. This follows on monomials and passes to the quotient because the target equations are unchanged. With the target equations already imposed, the eventual $(m-t)$th difference in $p$ is the section count. This is the source part of the division argument above.

For sequences with eventually constant $l$th differences, eventual pointwise comparison implies comparison of these constants. Otherwise the positive gap in the opposite direction propagates down to the original functions by repeated summation. Restricting a sequence to even indices multiplies its eventual $l$th difference by $2^l$, by iterating $u(2p+2)-u(2p)=\Delta u(2p)+\Delta u(2p+1)$. Thus the source change increases the count by a factor of at most $2^{m-t}$. Interchange the source and target lists, replacing $t$ by $m-t$. The target change costs at most $2^t$ by the same argument. Combining both comparisons proves the claim, uniformly in the iterate.
\par\endgroup\clearpage
\section{Lean formalization and reproducibility}\label{sec:verification}
\begingroup\small
\subsection{From the paper to the declarations}
The accompanying Lean~4 project formalizes Theorems~\ref{thm:all}--\ref{thm:pair} with the conventions below. All names in this appendix are relative to \texttt{Dynamics}. Theorem numbers within Lean names refer to an earlier arrangement of the paper. The file \texttt{Theorem-map.tsv} gives source paths and \texttt{Mapped-statements.txt} gives the corresponding types. For Theorem~\ref{thm:all} start with \texttt{Dynamics/NguyenResult.lean}. The family index in that file starts at zero.

\medskip
\renewcommand{\arraystretch}{1.13}\noindent\begin{tabular}{@{}p{.272\linewidth}p{.682\linewidth}@{}}
\toprule
\textbf{Main results} & \textbf{Lean declarations}\\
\midrule
Theorem~\ref{thm:all}, base family & \texttt{GeoAnalytic.Five.theorem\_six}\\
Theorem~\ref{thm:all}, powers & \texttt{Nguyen.realization}, \texttt{Nguyen.every\_index}\\
Theorem~\ref{thm:all}, field & \texttt{Nguyen.nguyen}\\
Theorem~\ref{thm:arithmetic}(i) & \texttt{GeoAnalytic.Eight.theorem\_eight\_full}\\
Theorem~\ref{thm:arithmetic}(ii) & \texttt{GeoAnalytic.Seven.theorem\_seven\_full}\\
Theorems~\ref{thm:renewal}, \ref{thm:pair} and \ref{thm:decisionexact} & \texttt{CM.theorems\_three\_and\_nine}\\
Equation codes & \texttt{GeoTropical.Equations.theorems\_three\_and\_nine\_codes}\\
\midrule
\textbf{Further results} & \\
\midrule
Theorem~\ref{thm:independent} & \texttt{GeoAnalytic.Four.theorem\_five}\\
Theorem~\ref{thm:fixedarithmetic} & \texttt{CM.FixedMap.theorem\_four\_full}\\
Theorem~\ref{thm:leading} & \texttt{CM.Leading.ProductMap.theorem\_one\_full}\\
Theorem~\ref{thm:degreecode} & \texttt{CM.DegreeRead.theorem\_two\_full}\\
Theorem~\ref{thm:polyhigher}(1) & \texttt{Radial.Split.theorem\_ten\_one\_ordered}\\
Theorem~\ref{thm:polyhigher}(2) & \texttt{CM.Higher.Inverse.geometric\_all\_fields}\\
Bounded family & \texttt{CM.Higher.Bounded.geometric\_bounded}\\
\bottomrule
\end{tabular}\par\medskip

\begingroup\raggedright\noindent For Lemma~\ref{crit:sep} see \texttt{Degrees.independent\_of\_separated} and \texttt{Degrees.separated\_degrees}. The following entries give the derivations of four later corollaries.

\begin{itemize}[itemsep=3pt]
\item Corollary~\ref{cor:lists} uses \texttt{CM.corollary\_lists} for the parameter family and \texttt{GeoTropical.Equations.corollary\_lists\_codes} for the equation codes.
\item Corollary~\ref{cor:indfixed} is \texttt{CM.Serial.corollary\_five\_three}. The field \texttt{SerialFamily.limit} includes transcendence and the exponential bound on convergence.
\item Corollary~\ref{cor:renewalseries} is \texttt{CM.Dominant.corollary\_three\_two}.
\item For Corollary~\ref{cor:onecall}, the height assertion follows from \texttt{CM.Leading.single\_leading} and the stationary permuted point in \texttt{CM.Leading.ProductMap} (see \texttt{raw\_c} and \texttt{arith}). For the degree assertion take either selected block in \texttt{CM.DegreeRead.theorem\_two\_full}, using the rational and Liouville alternatives of \texttt{CM.LeadingComplete}.
\end{itemize}\par\endgroup

\subsection{Definitions and scope}
A birational map is given by rational functions with inverse identities at a generic tuple or by an automorphism of the rational function field. The first degree is the common degree of primitive homogeneous coordinates. In Theorem~\ref{thm:all}, \texttt{Nguyen.DegreeLimit} uses ordinary graph sections with independent coefficients, including in positive characteristic. The algebraic numbers are the relative algebraic closure of $\Q$ in $\mathbb C$. Theorem~\ref{thm:polyhigher} uses the stated split and line sections.
\par\endgroup
\clearpage
\begingroup\small
The height over a number field is the absolute logarithmic height. Over a one-variable function field we use degree units. The inputs to a decision procedure are finite codes for equations, shear data or points. On a promised family, correctness is required on every member. Theorem~\ref{thm:decisionexact} classifies predicates on the integer parameter. Corollary~\ref{cor:generalcomparison} gives hardness for expression codes.

\tagline{Further deductions}
The unnumbered corollaries are mathematical deductions in the text. The formal verification claim excludes the comparison with projective intersection theory in Section~\ref{sec:graphchart}, the sharper dimensions and countability argument in Section~\ref{sec:smaller}, the quadratic limit in Section~\ref{sec:eight}, or the upper bounds using Xie's algorithm. It also excludes the passage from Theorem~\ref{thm:polyhigher} to ordinary higher degrees, the counterexample to the weak Perron conjecture and the extension of decision problems in Section~\ref{sec:alldecisions}. The interpretation of definitions, the exposition and the attribution of earlier results require mathematical review.

\subsection{Source archive and reproduction}\label{sec:reproduce}
The Lean sources are available in \href{https://github.com/thomasrcoverdale-debug/Dynamical-Degrees/releases/tag/v1.0.0}{release \texttt{v1.0.0}} of the following repository.
\begin{center}
\url{https://github.com/thomasrcoverdale-debug/Dynamical-Degrees}
\end{center}
Under \emph{Assets}, download \href{https://github.com/thomasrcoverdale-debug/Dynamical-Degrees/releases/download/v1.0.0/Dynamical-degrees-Lean-2.zip}{\texttt{Dynamical-degrees-Lean-2.zip}}. The two automatically generated source bundles contain only the repository files.
The archive contains Lean~4.19.0 sources with mathlib pinned to \texttt{v4.19.0}. The internal package version \texttt{9.0.0} identifies the proof sources retained from the earlier manuscript. The following SHA-256 digests identify the exact release asset and its source manifest, respectively.
\begin{flushleft}\small\ttfamily
Dynamical-degrees-Lean-2.zip\\
203662d53fec2178f3c873d78c602ae73080cf97dcd74be488107a8971026686\\[4pt]
Lean-sources.sha256\\
2ae26c7338174e2e63f2244bac38a6322fb79a0092555fcd193ba5522462b322
\end{flushleft}
With Git, elan, Python~3.10 or later, GNU coreutils and network access, run the following in Bash from the download directory. Compare each of the first two digests with the values above.
\begin{verbatim}
sha256sum Dynamical-degrees-Lean-2.zip
unzip Dynamical-degrees-Lean-2.zip
cd Dynamical-Degrees
sha256sum Lean-sources.sha256
sha256sum -c SHA256SUMS
lake update
lake exe cache get
PROOF_JOBS=2 lake env python3 verify.py
\end{verbatim}
The script builds the local modules from source in a fresh directory, checks the axiom dependencies, elaborates the listed statements and replays the local declarations in Lean's kernel with the external libraries imported. Set \texttt{PROOF\_JOBS=1} to reduce peak memory.

\tagline{Verification record}
We repeated the audit and kernel replay on the existing build after checking the source manifest. The transitive audit covers 8,120 theorem occurrences in 795 modules and reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Kernel replay checks 10,879 logical constants and matches 8,029 distinct theorem proofs, with 91 identical repetitions. See \texttt{CHECKS.txt}, \texttt{Audit.log} and \texttt{Replay.txt} for the build history and results.
\par\endgroup
\clearpage
\phantomsection\pdfbookmark[1]{References}{biblist}

\end{document}